\documentclass[12pt,letterpaper]{article}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage[width=5.72in,height=8.05in,headheight=16pt]{geometry}
\usepackage{amsmath,amssymb,amsthm,mathtools,booktabs,microtype,enumitem}
\usepackage{xcolor}
\definecolor{sea}{RGB}{15,69,89}
\usepackage[colorlinks,linkcolor=sea,citecolor=sea,urlcolor=sea,
pdftitle={Undecidable integral points on smooth plane quartics},
pdfauthor={David Ganz},
pdfsubject={Integral points on curves over infinite algebraic extensions}]{hyperref}
\setlist{leftmargin=1.7em}
\newtheorem{main}{Theorem}

\newtheorem{thm}{Theorem}[section]
\newtheorem{lem}[thm]{Lemma}
\newtheorem{prop}[thm]{Proposition}
\newtheorem{cor}[thm]{Corollary}
\theoremstyle{definition}

\newtheorem{remark}[thm]{Remark}
\newcommand{\N}{\mathbb N}
\newcommand{\Z}{\mathbb Z}
\newcommand{\Q}{\mathbb Q}
\newcommand{\R}{\mathbb R}
\newcommand{\F}{\mathbb F}
\newcommand{\PP}{\mathbb P}

\newcommand{\OO}{\mathcal O}
\newcommand{\cP}{\mathcal P}
\newcommand{\cS}{\mathcal S}
\newcommand{\Qb}{\overline{\Q}}
\newcommand{\Gal}{\operatorname{Gal}}
\newcommand{\Pic}{\operatorname{Pic}}
\newcommand{\Sym}{\operatorname{Sym}}
\newcommand{\ord}{\operatorname{ord}}
\newcommand{\Br}{\operatorname{Br}}
\newcommand{\Cl}{\operatorname{Cl}}
\newcommand{\rk}{\operatorname{rank}}
\newcommand{\ax}[1]{\href{https://arxiv.org/abs/#1}{arXiv:#1}}
\newcommand{\hx}[1]{\href{https://hexagonmath.org/pdf/#1v1}{Hexagon #1v1}}

\title{\bfseries Undecidable integral points on smooth plane quartics}
\author{David Ganz}
\date{December 2026}
\begin{document}
\maketitle
\begin{abstract}
We construct a computable algebraic extension of the rationals in
which it is undecidable whether an affine plane quartic has an
integral point. The projective closures are smooth and meet the
line at infinity in four distinct points. Every equation has smooth
integral points at every prime. Each has only finitely many solutions
even after a prescribed finite localization. A positive instance
has a witness with first coordinate in $\mathbb Z[\sqrt2]$ and
second coordinate of degree at most six.

The proof isolates one pencil of lines using integral cubic points
on the third symmetric power. Ramification then records a single
enumeration event in a cyclic cubic extension. We also construct
totally real multiquadratic towers with a different family of
quartics of geometric genus two. One sequence detects arbitrary
sets after finite base change and inversion of all but an
arbitrarily sparse infinite set of primes. We describe which
local arithmetic remains unchanged as the global point sets vary.
\end{abstract}

\section{Introduction}\label{intro}

Smoothness at infinity imposes a substantive restriction on
a plane equation of degree four. A smooth plane quartic is a
canonically embedded curve of genus three. It has degree-three
pencils obtained by projection from its points and no pencil of
degree two. A plane quartic with a cusp can have a degree-two
pencil on its normalization. The arithmetic constructions below
use both possibilities.

Write $\OO_F$ for the algebraic integers in a field $F\subseteq\Qb$
and, for a set of rational primes $S$, put
\[
 R(F,S)=\OO_F[1/p:p\in S].
\]
All rings contain the identity. Computability for subfields means
decidable membership in a fixed effective algebraic closure of
$\Q$. We call a field \emph{effectively Northcott} if a terminating
algorithm lists its elements of absolute multiplicative Weil height
at most a given positive rational bound. Our inputs are indexed by
$\N=\{0,1,\ldots\}$. By a trace of a sequence of equations over a
ring we mean the set of indices for which that ring supplies an
affine solution.

\begin{main}\label{main:a}
Fix a number field $E$, a finite set $S$ of rational primes and
a computably enumerable set $W\subseteq\N$. There are an effectively
Northcott computable field $K$ containing $E$ and a computable
sequence of polynomials $D_i(T,Y)\in\Z[T,Y]$ of total degree four
with the following properties.
\begin{enumerate}[label=(\roman*)]
\item The projective plane closures of the affine curves $D_i=0$
are smooth and geometrically integral. Each has four distinct
geometric points at infinity, just one of which is $K$-rational.
\item Each affine curve has a real point and, at every rational
prime $p$, a $\Z_p$-point at which one partial derivative is a unit.
\item For each $i$ the set of $R(K,S)$-points is finite. For every
ring $\OO_K\subseteq R\subseteq R(K,S)$,
\[
  \exists (T,Y)\in R^2\quad D_i(T,Y)=0
                \quad\Longleftrightarrow\quad i\in W .
\]
On a positive instance one may require $T\in\Z[\sqrt2]$ and
$Y\in\OO_K$ with $Y^3\in\Z[\sqrt2]$.
\item There is a fixed number field $B$ containing $E$ and
$\Q(\sqrt2)$ such that
$K/B$ has Galois group a countably infinite product of cyclic groups
of order three. Each positive witness in (iii) may be chosen
in a cyclic cubic subextension over $B$.
\end{enumerate}
The construction is uniform in finite presentations of $E,S$ and
an enumeration index of $W$.
\end{main}

For example, with $W$ the halting set, the problem remains
undecidable on the promise that the entire list of integral
solutions is finite and each local test in (ii) succeeds. The
positive witness can even be sought with the two absolute degree
bounds two and six. For the second coordinate the equation
$Y^3\in\Z[\sqrt2]$ is stronger than the degree bound alone.
The rational point at infinity solves every projective instance.
The contrast concerns the given affine open and its specified
integral model.

Theorem~\ref{main:a} varies both $K$ and the sequence with $W$.
There is another useful choice. Construct all the cubic steps, then
select a subfield. Say that $L/M$ is \emph{everywhere split} if
each finite subextension splits completely at each place of $M$.
For the infinite base fields here the completions are finite
extensions of rational local fields at the finite places. We verify
splitting by describing tensor products with those completions.

\begin{main}\label{main:b}
For the given $E,S$ there are fixed computable effectively Northcott
fields $M\subset L$, both containing $E$, and a single computable
sequence as in Theorem~\ref{main:a}(i)--(ii). The extension $L/M$
is everywhere split. There are intermediate fields $K_A$ for all
$A\subseteq\N$ such that the trace over every ring between
$\OO_{K_A}$ and $R(K_A,S)$ is $A$. The finiteness and witness
assertions in Theorem~\ref{main:a}(iii) hold. The map $A\mapsto K_A$
preserves and reflects inclusion and takes nonempty intersections
and unions to intersections and composita. Membership in $K_A$
has the Turing degree of $A$.

For every rational prime $p$ the nested triples
\[
  (\OO_M,\OO_{K_A},\OO_L)\otimes_\Z\Z_p
\]
are isomorphic as $A$ varies, fixing the first ring pointwise.
There are also two computable intermediate fields with isomorphic
such triples and traces respectively empty and the halting set
for a common computable sequence, using a second choice of
$M,L$ and sequence.
\end{main}

The last assertion does not follow by specializing the first one
to a noncomputable set. The difference lies in whether existence of
an individual radical in the ambient field is settled at a known
stage. We prove both versions in Section~\ref{cubicchoice}.

Our other construction permits an infinite set of denominators and
movement of the number field in the upper bound. It uses affine
plane quartics whose normalizations have genus two. The notation
$K_A$ in the next theorem is independent of the preceding fields.

\begin{main}\label{main:c}
Let $h:\N\to\N$ be computable, nondecreasing and unbounded.
There are fixed computable effectively Northcott totally real
multiquadratic fields $M\subset L$ with $L/M$ everywhere split, a
computable set of rational primes $\cP$ and a computable sequence
$X_n$ of smooth geometrically integral affine plane quartics over
$\Q$ given by integral equations. The complement of $\cP$ is infinite,
$\cP$ has relative prime density one and
\[
 \#\{p\le x:p\notin\cP\}=o(h(\lfloor x\rfloor)).
\]
For every $A\subseteq\N$ there is $M\subseteq K_A\subseteq L$
such that for every number field $E$ and finite set $T$ of rational
primes, whenever $n\ge N(E,T)$,
\begin{align*}
 \# X_n(R)&<\infty, &
 X_n(R)\ne\varnothing&\ \Longleftrightarrow\ n\in A
\end{align*}
simultaneously for all rings
\[
   \OO_{K_A}\subseteq R\subseteq R(EK_A,\cP\cup T).
\]
The cutoff is computable from $E,T$ alone with $N(\Q,\varnothing)=0$.
Every $X_n$ has infinitely many $\OO_L$-points.

One choice of $K_A$ has the lattice and degree properties of
Theorem~\ref{main:b}. Alternatively, every computably enumerable
$A$ is realized by a computable field uniformly from an enumeration
index, with the same $M,L,\cP,X_n$ and cutoffs.
\end{main}

Each finite extension of $K_A$ inside $\Qb$ has the form $EK_A$
for a number field $E$, since finitely many generators over $K_A$
also generate a finite extension of $\Q$. The inclusions of rings
in Theorem~\ref{main:c} require no effective presentation of the
intermediate ring. The uniformity concerns the trace, and the
point sets themselves may differ. The cutoff prevents an
immediate contradiction. For a single missing index one could
always take $E$ large enough to contain the coordinates of an
integral witness upstairs.

We will also give a polynomial-parameter variant of
Theorem~\ref{main:c} with finite denominators in
Section~\ref{polynomial}. This variant uses the construction of
a specified preprint of Zhu as an external input. Theorems
\ref{main:a}--\ref{main:c} are proved directly, using the general
theorems cited in their proofs. In particular neither the
genus-three reduction nor the density estimate depends on the
validity of a programmable tower asserted in a preprint.

\subsection{Background and route of proof}

Diophantine undecidability over the integers follows from the
work of Davis, Putnam, Robinson and Matiyasevich
\cite{DPR,Matiyasevich}. The ground ring matters sharply when
one restricts degrees, the number of variables, or denominators.
Poonen \cite{Poonen} used elliptic curves to obtain undecidability
over certain subrings of $\Q$ inverting a set of primes of density
one. Here the extensions of the fraction field carry the
enumeration. The arguments do not decide Hilbert's tenth problem
over $\Q$ or the corresponding binary quartic problem over $\Z$.

Several constructions of Zhu lead directly to the questions
studied here. On a genus-two normalization the hyperelliptic
pencil can record a quadratic extension
\cite{ZhuCusp,ZhuQuartic}. Rank bounds permit a very sparse
complement of the set of denominators
\cite{ZhuAlmost,ZhuCusp}. Cubic extensions occur in constructions
with a genus-four curve on a quadric
\cite{ZhuFinite,ZhuCubic}. In particular the cyclic cubic argument
in \cite[Lemma 2.1]{ZhuCubic} uses a proper dimension inequality
for an image in a Jacobian. At genus three the third symmetric
power already fills the Jacobian. For a plane quartic, retaining
the divisor at infinity provides another way to use the Abel map.

The geometric input in Part~\ref{partgeom} is closely related to
Levin's theory of integral points of bounded degree
\cite{Levin}. We give two ways to pass to a pencil, one using
Levin's Theorem 5.5 and one tracking local heights in the
approximation theorem of Faltings \cite{Faltings}. The essential
additional step for a plane quartic is to control all the other
pencils. A line through an affine center sees four distinct
punctures. A line through the one rational point at infinity
instead comes from a parallel class of affine lines.

For Theorem~\ref{main:a} an individual index must be able to wait
arbitrarily long before it is acted upon. Part~\ref{partcubic}
reserves a prime for that index. At all other indices a cubic
radical arising from a vertical fiber is forced to be unramified
at the reserved prime. The effective list at each finite stage
uses a reduction to superelliptic equations. Finiteness of the
exceptional cubic points is needed only to prove that the search
terminates.

Part~\ref{partquad} changes the geometry. The quadratic tower has
infinitely many opportunities to add points on any one label.
Obstruction primes are chosen anew at each step. The degree
bound in a sieve and a uniform bound for points in terms of the
Jacobian rank control the number of denominator primes that
must be withheld. The timing of the rank estimate is important
because its implied point-count constant need not be known.

Part~\ref{partlocal} describes subfields of both towers using
linear algebra on radical classes. The subfields can be locally
isomorphic even as subrings of a common ambient ring. We include
the consequences for quadratic forms and Brauer groups since
they delineate the arithmetic retained under the inclusions.
The last sections give consequences for effective decision
problems and a separate application with polynomial parameters.

\tableofcontents

\part{Pencils and integral points}\label{partgeom}

\section{Arithmetic conventions}\label{conventions}

\subsection{Places and affine models}

At a finite place $v$ of a number field $F$ we normalize the
absolute value by $|p|_v=p^{-1}$ for the rational prime below it,
and use $\ord_v$ for the integer valuation of a uniformizer
normalized to one. Thus
\[
 |x|_v=p^{-\ord_v(x)/e(v/p)}.
\]
At an infinite place we use the usual modulus. In sums over all
places of $F$ use weights
\[
 n_v=\frac{[F_v:\Q_v]}{[F:\Q]},
\]
where $\Q_v$ denotes the rational completion underneath. A local
height included in a sum will absorb this weight. In particular
the logarithmic affine height of an algebraic number $\alpha\in F$
is
\[
 \log H(\alpha)=\sum_v n_v\log\max(1,|\alpha|_v).
\]
It is independent of the choice of $F$. We use the product
formula with these same weights.

For a finite set $V$ of places of $F$ containing all infinite
places, write $\OO_{F,V}$ for the elements integral outside $V$.
Whenever a point is defined over an extension of $F$, the same
condition uses \emph{all} places above places outside $V$.
In an affine embedding over $F$ integrality is imposed on every
coordinate. When using finiteness theorems we may enlarge $V$
by a fixed finite set to change a model. We will keep track of
the distinction between this enlargement in a finiteness argument
and an actual change in the ring defining a decision problem.

For $F$ infinite algebraic and $S$ any set of rational primes,
an element of a number subfield $F_0\subset F$ lies in $R(F,S)$
if and only if it lies in $R(F_0,S)$. One way to see this is to
clear a finite product of primes in $S$ and use the definition
of integrality over $\Z$. For a directed union of fields,
\begin{equation}\label{eq:direct}
 R\left(\bigcup_i F_i,S\right)=\bigcup_i R(F_i,S).
\end{equation}
The same holds with an increasing union of sets $S_i$ on the
right and $S=\bigcup_i S_i$ on the left. Every finite tuple of
coordinates uses only a finite layer and finitely many denominators.
These elementary observations will allow us to recover points
in the limit without any compactness argument on affine spaces.

\subsection{Finite fields of definition and algorithms}

We use exact arithmetic of algebraic numbers, including polynomial
factorization in a number field, ideal factorization, enumeration
of units modulo powers in a finite localization and the class
group. These procedures can be used without complexity bounds.
For background see Cohen \cite{Cohen} and the effective arithmetic
in \cite{BEG}. In particular a finite basis of localized units
modulo torsion can be found from ordinary units and relations
among finitely many prime ideals in the class group. For the latter
assertion consider the divisor map on the finite places in $V$,
\[
  \OO_{F,V}^{\times}\longrightarrow
              \bigoplus_{v\in V_{\rm fin}}\Z[v].
\]
Its image is the kernel of the class map, and its kernel consists
of the ordinary units. Once generators of the image are known,
generators of the corresponding principal fractional ideals give
lifts. Finite quotients by powers are then computable. We use the
standard unconditional algorithms, for which even a full search
up to a proven discriminant bound is permissible.

For a degree bound $d$ and a known bound on $H(\alpha)$ one can
list all possibilities in $\Qb$. For example, if a primitive
minimal polynomial has positive leading coefficient $c$, degree
$r\le d$ and roots $\alpha_1,\ldots,\alpha_r$, then
\[
 c\prod_{j=1}^r\max(1,|\alpha_j|)=H(\alpha)^r.
\]
Each coefficient has absolute value at most $2^r H(\alpha)^r$.
Enumerating integral polynomials within this bound and testing
the algebraic roots is enough. This also explains the effectiveness
of Northcott's theorem \cite{Northcott} used below in a fixed finite
layer. No bound on the degree of points in the full infinite field
is available from finite generation. We obtain one from
ramification.

\subsection{Divisors in symmetric powers}

Let $C$ be a smooth projective geometrically integral curve over a
number field $F$, of genus $g\ge2$. Write $C^{(r)}=\Sym^r C$.
A closed point of degree $r$ in characteristic zero gives a
reduced effective divisor
\[
 D=P_1+\cdots+P_r\in C^{(r)}(F)
\]
whose geometric support is a single Galois orbit. Distinct
embeddings of the residue field give the $P_j$. Write
$h^0(D)=\dim H^0(C,\OO_C(D))$. This dimension is unchanged by
field extension. The Abel morphism
\[
 \pi_r:C^{(r)}\longrightarrow \Pic^r(C)
\]
has fiber over the class of $D$ equal to the complete linear
system $|D|$, of dimension $h^0(D)-1$. We use these classical
properties and the relation between $\Pic^{g-1}$ and the theta
divisor as in \cite{ACGH}. In the applications there is a rational
point on $C$, so the relevant Picard varieties can all be identified
with the Jacobian by translation over $F$.

The following observation explains why a bound on the degree
of a rational map can control degree-exact closed points.
If $\phi:C\to\PP^1$ is nonconstant of degree at most $r$ over $F$
and $\phi(P_1)\in\PP^1(F)$, then its fiber over that value
contains the entire orbit. Counting multiplicities shows that
$\deg\phi=r$ and this fiber divisor is exactly $D$. In particular
$h^0(D)\ge2$. There is no room in this fiber for any fixed
auxiliary point.

\section{The Abel map in degree equal to the genus}\label{abel}

Here is the arithmetic finiteness assertion used in both
constructions. We include its short derivation from Levin's theorem
and a second proof by heights. The second proof explains why
dominance of the Abel map causes no loss once one puncture is
retained.

\begin{lem}\label{lem:abel}
Let $C/F$ be as above, $P\in C(F)$ and $V$ finite containing
the archimedean places. Consider degree-$g$ closed points whose
conjugates are integral with respect to $P$ outside $V$, with
a common integral model. There are only finitely many such
points for which the orbit divisor $D$ satisfies $h^0(D)=1$.
\end{lem}

\begin{proof}[Proof using Levin]
Levin \cite[Theorem 5.5]{Levin}, applied to the divisor $P$,
puts all but finitely many geometric points of degree at most
$g$ in the set under consideration over rational values of
nonconstant $F$-rational functions of degree at most $g$. A
larger set of points integral for the single puncture suffices
if we began with several punctures. For points of degree exactly
$g$ the preceding orbit argument gives $h^0(D)\ge2$. This is
the required finiteness.
\end{proof}

\subsection{A direct local-height argument}

We use the following form of Faltings' approximation theorem
\cite[Theorem 2]{Faltings}. If $J$ is an abelian variety over
a number field, $Z$ a proper irreducible effective reduced
divisor on $J$, $L$ ample and $V$ a finite set of places, then
for every $\epsilon>0$ and every $z\in J(F)\setminus Z$ one has
\begin{equation}\label{eq:falt}
 \sum_{v\in V}\lambda_{Z,v}(z)\le
      \epsilon h_L(z)+O_\epsilon(1).
\end{equation}
To pass from the one-place statement, use the version with norms
of local defining equations, taking negative logarithms. On a
finite collection of bounded charts covering the local points
the resulting functions are local heights up to bounded terms.
An ample height used for approximation can be bounded above by
a constant times $h_L+O(1)$. Take the exponent small enough at
each of the finitely many places, incorporating the weights $n_v$.
The finitely many exceptional rational points outside $Z$ at
each place are absorbed by increasing the constant. This form
applies at finite as well as infinite places. The use of local
equations allows the divisor itself to be singular.

\begin{proof}[Second proof of Lemma~\ref{lem:abel}]
Let $Y=C^{(g)}$, $\pi=\pi_g$, and let $H\subset Y$ be the
divisor of effective cycles containing $P$. Under the quotient
morphism $\rho:C^g\to Y$ one has
\[
 \rho^*H=\sum_{j=1}^g\operatorname{pr}_j^*(P).
\]
This can be checked at the generic point of each component,
where the coordinates are distinct and $\rho$ is unramified.
The right hand side is ample by the exterior product description.
Since $\rho$ is finite surjective, $H$ is ample. In particular
the height for incidence with just one point controls all
directions on the symmetric power.

Translate $\Pic^g(C)$ to $J=\Pic^0(C)$ by subtracting $gP$.
The image of $H$ under $\pi$ is
\[
 \Theta=\{[E-(g-1)P]: E\in C^{(g-1)}\},
\]
a reduced irreducible theta divisor. The map $\pi$ is surjective
by Riemann--Roch in degree $g$. Its pullback of $\Theta$ is an
effective Cartier divisor containing the prime divisor $H$,
so
\[
 \pi^*\Theta-H\ \text{is effective}.
\]
For a divisor $D$ in the lemma with $h^0(D)=1$ its class
$\pi(D)$ is outside $\Theta$. Otherwise one would have another
effective representative containing $P$, contrary to uniqueness
and the integrality hypothesis.

Choose model local heights outside a fixed enlargement $V'$ of
$V$, retaining good reduction of $C$, $P$ and the incidence
divisor. A cycle of the stated type specializes away from $H$ at
every place outside $V'$. Indeed after extending to split the
cycle, this is precisely the condition that none of its individual
points reduces to $P$ there. Consequently
\[
 h_H(D)=\sum_{v\in V'}\lambda_{H,v}(D)+O(1).
\]
We use the usual functoriality, additivity and boundedness below
of local heights of effective divisors on projective varieties,
as in \cite{HS}. At each of the fixed places, away from the
support of $\pi^*\Theta$,
\[
 \lambda_{H,v}(D)
   \le \lambda_{\pi^*\Theta,v}(D)+O_v(1)
   = \lambda_{\Theta,v}(\pi D)+O_v(1).
\]
There is no assertion of integrality of $\pi D$ with respect
to $\Theta$ outside $V'$. A reduction can gain effective
representatives even though the original divisor avoids $P$.
The inequalities above use only the places \emph{inside} $V'$.

Apply \eqref{eq:falt} with any ample line bundle $L$ on $J$.
We obtain
\[
 h_H(D)\le\epsilon h_L(\pi D)+O_\epsilon(1).
\]
For a sufficiently large integer $b>0$ the divisor class
$bH-\pi^*L$ is ample, so $h_L(\pi D)\le b h_H(D)+O(1)$.
Take $\epsilon<1/b$. This bounds $h_H(D)$ independently
of the closed point. Northcott finiteness on $Y(F)$ for an ample
height finishes the proof.
\end{proof}

\begin{remark}
A simple dimension argument about proper images in Jacobians would
be insufficient here. The exact source of the height bound is the
combination of an ample incidence divisor upstairs and a proper
divisor downstairs. Losing the puncture would lose the inequality
that bounds the global height by proximity at a fixed finite set.
\end{remark}

\section{The unique useful projection of a plane quartic}\label{pencil}

Let $C\subset\PP^2_F$ be a smooth geometrically integral plane
quartic over a number field. The genus formula gives $g=3$ and
adjunction gives $\omega_C\simeq\OO_C(1)$, with the full canonical
linear system cut out by lines. Write $H_\infty$ for the chosen
line at infinity and assume
\[
 H_\infty\cdot C=P+P_2+P_3+P_4
\]
with pairwise distinct points, of which $P$ is the only
$F$-point. Coordinates on $\PP^2\setminus H_\infty$ define
affine integrality outside a fixed finite set $V$ including
the archimedean places. At good places any integral point
specializes into the affine chart since its last homogeneous
coordinate can be taken equal to one.

\begin{prop}\label{prop:projection}
All but finitely many affine integral points of exact degree
three over $F$ project from $P$ to an $F$-rational pencil value.
Equivalently, their three conjugates are the residual divisor of
a line through $P$.
\end{prop}

\begin{proof}
Let $D$ be the conjugate triple. Enlarge $V$ by finitely many
places to ensure that affine integrality implies integrality for
the puncture $P$. By Lemma~\ref{lem:abel} we may restrict to
$h^0(D)\ge2$. The Riemann--Roch equality
\[
 h^0(D)-h^0(K_C-D)=3+1-3=1
\]
gives a nonzero section over $F$ of $\omega_C(-D)$. Its divisor
has degree one and hence consists of an $F$-point $Q$.
The canonical description gives
\[
 D+Q=\ell\cdot C
\]
for an $F$-line $\ell$. In particular, if $Q=P$ the assertion
holds. If $Q\ne P$, the assumption on $H_\infty$ makes $Q$
affine. The possible $Q$ form a finite set by the Mordell
conjecture proved by Faltings \cite{Mordell}.

Fix such an affine $Q$ and pass for the argument about integral
values to a fixed number field $F'$ containing all four punctures.
The four lines $QP_j$, with $P_1=P$, determine four distinct
points of the pencil at $Q$. Indeed a line through two of the
punctures is the line at infinity, which does not contain $Q$.
We claim that the pencil parameter of $\ell$ reduces away from
these four points at every place outside a fixed finite set
independent of $D$.

To see the claim, retain good reduction of the smooth plane
quartic, the affine center and the four distinct points of
intersection with infinity. We can also retain distinctness of
the four pencil parameters. Projection from $Q$ is the morphism
associated to lines with the fixed divisor $Q$ removed. It has
degree three, since a nontangent line contributes one copy of
$Q$ and three residual points. The same description holds in
the retained fibers. One can also argue directly with the
intersection divisor. If a line in the pencil reduces to a
line through $P_j$, the intersection divisor in the special
fiber contains $P_j$. Specialization of $D+Q$ gives this
intersection divisor, because the line cuts the curve properly
in the special fiber. For example, over a local extension
splitting $D$, restrict the homogeneous quartic to the line
with primitive integral coordinates. The resulting binary
quartic has a nonzero reduction, and its four linear factors
specialize with multiplicities. All four points of $D+Q$,
however, reduce to affine points. This proves the claim.

Choose coordinates on the pencil over $F'$ taking three of
the forbidden parameters to $0,1,\infty$. Enlarge the exceptional
set by the finitely many places where the coordinate change
has poor reduction. The parameter $t$ of the line now satisfies
\[
 t\in\OO_{F',V'}^\times,\qquad 1-t\in\OO_{F',V'}^\times
\]
for a fixed $V'$. The unit equation gives only finitely many
values, for instance by \cite{ESS}. Every value gives one
residual divisor. Taking the union over the finitely many
possible affine centers proves the proposition.
\end{proof}

\subsection{The two lower degrees}

For degree one there are already finitely many projective
points over $F$. In degree two there are only finitely many
integral points on this affine quartic over all quadratic
extensions of $F$ together. Indeed apply
\cite[Theorem 5.5]{Levin} with degree bound two and puncture $P$.
A rational function of degree one or two would make $C$ rational
or hyperelliptic, contradicting its genus and the canonical
embedding. Thus only the finite exceptional set can occur.
This is one reason that a construction based on successively
adjoining quadratic coordinates to a fixed number field cannot
simply be transferred to a plane quartic with smooth projective
closure.

Here is the corresponding assertion for a different geometry.
It will be needed in Part~\ref{partquad}.

\begin{prop}\label{prop:hyper}
Let $C/F$ be the smooth complete model of $z^2=f(x)$ for a
squarefree polynomial $f$ of degree six with nonzero square
leading coefficient. For a fixed finite set of allowed places,
all but finitely many affine integral points of degree two over
$F$ have $x\in F$.
\end{prop}

\begin{proof}
There are two rational points at infinity, as seen in the
chart with coordinates $1/x,z/x^3$. By Riemann--Hurwitz the
genus is two. Apply Lemma~\ref{lem:abel} with either point at
infinity. The integrality condition implies avoidance of these
punctures outside a fixed finite set, using the smooth model at
good places. For all but finitely many conjugate pairs $D$ one
has $h^0(D)\ge2$. Now $K_C-D$ has degree zero and admits a
nonzero section by Riemann--Roch. It is therefore trivial. The
degree-two fibers of $x$ form the canonical system, by the same
argument and $h^0(K_C)=2$. Hence $D$ is a fiber of $x$, over an
$F$-rational value because $D$ is defined over $F$.
\end{proof}

\subsection{The form of the ineffectivity}

Both propositions concern one fixed curve, one fixed number
field and a fixed finite set of allowed places. They do not give
a computable bound on the sizes of the exceptions. The following
elementary consequence will be useful. Suppose $F_j/F$ are
distinct extensions of the same prime degree $r\in\{2,3\}$,
and the corresponding proposition applies with a coordinate
$x$. If some $F_j$ supplies a point with $x\notin F$, then
the point generates $F_j$ and has exact degree $r$. It is
exceptional in the corresponding proposition. Thus only
finitely many $F_j$ have to be avoided. One may treat a
finite list of curves simultaneously.

The finiteness argument alone gives no means of recognizing an
exceptional extension. For that purpose we use lists of points
in a single given number field. This is a different problem,
with effective bounds in the models used here. We build one
extension at a time and apply the propositions afresh at each
step. The union of exceptional sets over all steps need not be
finite or effectively bounded.

\part{The cubic extension and the smooth closure}\label{partcubic}

\section{A quartic model amenable to finite lists}\label{cmodel}

Fix the number field $E$ and the finite set $S$ of primes
of Theorem~\ref{main:a}. Choose a finite normal extension
$B/\Q$ containing $E$, a primitive cube root of unity $\zeta$
and $\sqrt2$. Put $u=1+\sqrt2$. It is a unit of infinite order.
Fix a rational prime $c>100$ outside $S$ and unramified in $B$.
In particular no cube root of $c$ lies in $B$. We will maintain
this condition in all later fields by keeping $c$ unramified.

For distinct positive integers $a,b$ and a rational prime $d$
consider
\begin{equation}\label{eq:cmodel}
 g(X)=(X^2-a)(X^2-b),\qquad
 XY^3=cg(X),\qquad X=1+dT.
\end{equation}
The input polynomial is $XY^3-cg(X)$ with the indicated substitution.
The same $c$ works throughout the sequence. We temporarily distinguish
the $X$-model, in which $d$ is absent, from the $T$-model given to
the decision problem.

\begin{lem}\label{lem:cgeom}
In characteristic zero the plane closure of \eqref{eq:cmodel}
is a smooth geometrically integral quartic. The four geometric
points at infinity in the $X$-model are
\[
 [0:1:0],\qquad [1:\eta:0]\quad(\eta^3=c).
\]
Over a number field $F$ containing $B$ unramified over $\Q$ at $c$,
all but finitely many cubic integral points over $F$, for any
fixed finite set of allowed places, have $X\in F$.
\end{lem}

\begin{proof}
On the affine curve $X$ never vanishes since $cab\ne0$. At a
singular affine point the derivative $3XY^2$ would give $Y=0$,
forcing both $g(X)=0$ and $g'(X)=0$. This contradicts separability.
The homogeneous equation cuts the line at infinity in the zeros
of $X(Y^3-cX^3)$, all simple. Each such point is smooth, for
otherwise every line through it would meet the quartic with
multiplicity at least two or be a component. A smooth projective
plane curve is geometrically integral here since any two distinct
positive-degree geometric components would intersect by B\'ezout
and a repeated component would be singular.

The coordinate change $[T:Y:Z]\mapsto[dT+Z:Y:Z]$ is a projective
automorphism preserving the line at infinity. At every place of
$F$ over $c$ one has $\ord_v(c)=1$. Thus none of the three
$\eta$ belongs to $F$. The pencil from the remaining point
$[0:1:0]$ consists of the lines $X=\text{constant}$ and the
line at infinity. Proposition~\ref{prop:projection} applies.
If one starts with the $T$-model, integrality implies integrality
in the $X$-model.
\end{proof}

The factor $X$ on the left of \eqref{eq:cmodel} has two uses.
It supplies one point of the line section at infinity, and it
restricts the prime factors of an integral $X$. The second
property provides the effective test that complements the
ineffective geometric lemma.

\begin{prop}\label{prop:list}
Over a given number field $F$ with any finite set $V$ of allowed
places, all affine points in either model \eqref{eq:cmodel}
integral outside $V$ can be listed by a terminating algorithm.
\end{prop}

\begin{proof}
Let $V'$ consist of $V$, the archimedean places and the places
dividing $cab$. If $v\notin V'$ and $X$ has positive valuation,
the right hand side is a unit whereas the left has positive
valuation. Thus $X$ belongs to $\OO_{F,V'}^\times$.
Take representatives $r$ for
\[
 \OO_{F,V'}^\times/\OO_{F,V'}^{\times3}.
\]
Writing $X=rw^3$ with $w$ a unit in this larger ring gives the
equation
\begin{equation}\label{eq:cfinite}
 cg(X)=rZ^3,\qquad Z=wY.
\end{equation}
The effective superelliptic theorem of B\'erczes, Evertse and
Gy\H{o}ry \cite{BEG} bounds the heights of the $V'$-integral
solutions of \eqref{eq:cfinite}. Here the coefficient of the
third power is nonzero, the exponent is three and the polynomial
on the left has degree four with nonzero discriminant. These
are within the hypotheses of the theorem even when the leading
coefficient is a nonunit. We can therefore list all solutions.
For each one test for $w\in F$ with $w^3=X/r$, reconstruct $Y$
and filter for the original equation and the imposed integrality
conditions. The tests for $w$ are finite and $X=0$ cannot arise
from a genuine point. For the $T$-model also require
$(X-1)/d\in\OO_{F,V}$.
\end{proof}

\begin{remark}
A list for the $X$-model can be used before choosing $d$.
In contrast, a procedure enumerating points without a stopping
criterion would not allow us to choose $d$ to exclude all the
old points at once. Nor would it suffice to know only the
finiteness of the solution set over $F$.
\end{remark}

\section{Reserving an obstruction for each input}\label{marker}

We construct a sequence of labels $j\ge0$. A label specifies
integers $a_j,b_j,d_j$ in \eqref{eq:cmodel} and one auxiliary
prime $q_j$. Write
\[
 g_j(X)=(X^2-a_j)(X^2-b_j).
\]
At any finite time only finitely many labels have been introduced.
Every introduced label is called active and stays active for
the rest of the construction. A label may be served once,
meaning that a cubic extension will be taken in order to give
that equation an integral point. The choice of when to serve
a label will be made later. We first verify that there is no
limit on how long an active label can wait.

Let $F$ be the current number field above $B$. It will always
be obtained by successive cyclic cubic extensions and be
unramified over $\Q$ at $c$. The coefficients chosen at
previous labels have independent classes in $B^\times/B^{\times2}$.
This last condition is empty at the beginning.

\begin{lem}\label{lem:select}
One can choose the new label $j$ effectively with the following
properties.
\begin{enumerate}[label=(\alph*)]
\item The prime $q_j>100$ is outside $S$, different from $c$
and all earlier marker primes, unramified in $F$, and split
completely in $B$. For all $i\ne j$ already introduced, $a_i,b_i$
are both nonzero nonsquares modulo $q_j$. The new coefficients
$a_j,b_j$ are nonzero nonsquares at each earlier marker.
\item The positive integers $a_j,b_j$ are distinct. They have
no common odd prime factor, and preserve independence modulo
squares over $B$. They satisfy
\begin{align*}
 a_j&\equiv1+q_j\pmod {q_j^2}, & b_j&\equiv2\pmod{q_j},\\
 a_j&\equiv1+c^2\pmod {c^3}, & b_j&\equiv2\pmod{c}.
\end{align*}
Both are even. For each odd prime $p\le100$ take
$a_j\equiv1\bmod p$ and $b_j\equiv0\bmod p$.
\item The prime $d_j>100$ is outside $S$, is two modulo three,
and does not divide $c g_j(1)$. The $T$-model has no point in
$R(F,S)$.
\end{enumerate}
\end{lem}

\begin{proof}
Adjoin all the square roots of earlier coefficients to $B$.
This is normal over $\Q$ because the coefficients are rational
and $B/\Q$ is normal. Independence gives an automorphism
over $B$ reversing every one of the indicated square roots.
It is central over $\Q$. Indeed each rational automorphism of
the compositum sends each indicated root to itself or its
negative and preserves $B$. Thus the simultaneous sign change
commutes with it on generators. The Chebotarev density theorem
\cite{Neukirch} supplies infinitely many primes with this
Frobenius. Excluding the finitely many primes ramified in $F$,
the earlier markers, prime divisors of earlier coefficients,
$c$, small primes and $S$ leaves a possible $q_j$. In the
empty case we just impose complete splitting in $B$.
All conditions required of $q_j$ can be tested directly.

Choose two distinct auxiliary odd primes, avoiding all primes
in the congruences, all earlier coefficients, the ramification
of $B$ and each other. Require valuation one of $a_j$ at the
first and valuation zero at the second, and reverse these
requirements for $b_j$. Together with the listed congruences
and nonsquare residues at earlier marker primes these conditions
are compatible by the Chinese remainder theorem. Choose $a_j$
first. Then at any additional odd prime dividing $a_j$ require
that $b_j$ be a unit. No previously specified congruence forces
an odd common divisor. This constructs the pair. In a relation
modulo squares over $B$ the two new valuation tests force the
two new exponents to be zero modulo two. Independence follows
by induction. The congruence at $q_j$ also implies distinctness.

At each place of $F$ above $q_j$ we have
$\ord_v(cg_j(1))=1$. Hence $X=1$ cannot occur even over the
field in $XY^3=cg_j(X)$. Use Proposition~\ref{prop:list} for
the $X$-model over $R(F,S)$, before $d_j$ has been chosen.
For each of the finitely many $(X,Y)$ on the list, only finitely
many rational primes $d\notin S$ satisfy
\[
 X-1\in dR(F,S)
\]
since $X-1\ne0$. All can be excluded by ideal factorization.
Choose $d_j$ among the remaining primes congruent to two
modulo three with the further restrictions of (c). Infinitely
many exist by the prime number theorem for progressions, or
by the elementary infinitude argument in this residue class.
Then $X=1+d_jT$ excludes every point of the old list.
\end{proof}

For clarity, the divisibility condition on $X-1$ is imposed on
the original integral problem after choosing $d_j$. At future
stages an extension of $F$ could in principle supply new
$X$-coordinates. Our extension test will ensure that this never
happens at the first step where a point appears, relative to
the field immediately preceding that step.

\begin{lem}\label{lem:avoid}
Let $i,j$ be distinct active labels and let $F'$ be any finite
extension of $B$ obtained by a tower of cyclic cubic steps.
Assume an $R(F',S)$-point on the $T$-model at label $i$. At
each place of $F'$ over $q_j$, both $X$ and $cg_i(X)/X$ are units.
The latter also holds for any local unit $X$ in $F'$ over $q_j$,
without assuming a solution.
\end{lem}

\begin{proof}
The prime $q_j$ splits completely in $B$. Each residue degree
over $B$ in the tower is odd, since at an individual cyclic
step the residue degree divides three. Both $a_i,b_i$ are
nonsquares in the prime field at this prime, whether $i$ was
chosen before or after $j$. They stay nonsquares under an odd
degree extension of finite fields. Thus $g_i$ has no root in
the residue field. As $q_j\notin S$ and $q_j\ne c$, the equation
forces $X$ to be a unit. The assertion about $cg_i(X)/X$
follows as well.
\end{proof}

\section{Local points at all primes}\label{localpoints}

We verify local solubility directly over the rational completions.
It would be insufficient here to know just that the curve has a
point at infinity or that an integral point will appear over
a larger local field.

\begin{prop}\label{prop:local}
For each label of Lemma~\ref{lem:select} the equation in $T,Y$
has a smooth point modulo every rational prime, with a lift to
$\Z_p$. It has a real point.
\end{prop}

\begin{proof}
Omit the label from the notation. At $p=d$ the value of $X$
is forced to be one modulo $p$. Since $p\equiv2\bmod 3$, cubing
is a bijection of the residue field. Take $Y^3=cg(1)\not\equiv0$
there. The derivative $3XY^2$ is nonzero. At all other primes
the change from $T$ to $X$ is invertible modulo $p$.

At $p=c$ take $X=0$ and $Y=1$. The $X$-derivative of
$XY^3-cg(X)$ is then one. At two the choice $X=Y=1$ works
since both coefficients are even and $c$ is odd, and the
$Y$-derivative is a unit. At each odd prime $p\le100$ take
$X=1$, $Y=0$. The reduction of $g$ is
$(X^2-1)X^2$, which has a simple root at one. This includes
the prime three.

Let $p>100$ be any remaining prime. Work over $\F_p$ and take
the smooth complete model of the function field
\[
 Y^3=c(X^2-a)(X^2-b)/X .
\]
We allow bad reduction of the displayed plane model. The
function on the right has order $-1$ or $1$ at zero, since
$a,b$ are not both divisible by $p$. It is therefore a noncube
even after extension of the constant field to an algebraic
closure. This makes the degree-three cover geometrically integral.
It is tame. Branching can occur at zero and at the at most four
distinct roots of $g$, while the pole at infinity has order three
and is geometrically unramified. A branch point contributes two
to the ramification term. Riemann--Hurwitz gives
\[
 2g_{\rm mod}-2\le -6+2\cdot5=4,
\]
where $g_{\rm mod}$ is the genus of this smooth complete model.
The Hasse--Weil bound \cite{Weil} gives at least
$p+1-6\sqrt p>18$ rational points. The fibers over zero,
infinity and the geometric roots of $g$ contain at most
$3(2+4)=18$ geometric points. Some rational point therefore
avoids all those fibers. It yields finite nonzero coordinates
$X,Y$ on the given equation, with $3XY^2\ne0$.

In all cases Hensel lifting in a coordinate with unit derivative
gives the required integral local point. For the real point set
$T=0$ and take the real cube root of $cg(1)$.
\end{proof}

\begin{cor}\label{cor:finite}
For every positive integer $m$ there is a solution modulo $m$.
In fact the solutions can be chosen compatibly under all
divisibility maps of the moduli.
\end{cor}
\begin{proof}
Choose a lifted solution at every prime and use the Chinese
remainder theorem on the indicated reductions. Equivalently
these solutions give a point in $\prod_p\Z_p$.
\end{proof}

\section{Adding one integral point after an arbitrary wait}\label{cstep}

Assume the current field $F$ is as in Section~\ref{marker}.
Each active label $j$ still waiting for service has $q_j$
unramified in $F$. This is true at introduction. The next
proposition preserves this invariant for all labels except
the one actually served. We also require the addition of a
large ramified prime for later height control.

\begin{prop}\label{prop:cstep}
Given a waiting label $j$ and an integer $s\ge1$, there is an
effective choice of $A\in\Z[\sqrt2]\setminus\{0\}$ such that
$F'=F(\sqrt[3]{A})$ has the following properties.
\begin{enumerate}[label=(\roman*)]
\item The extension is cyclic cubic, totally ramified at all
places above $q_j$, unramified at all places over $c$ and over
every other active marker. There is a prime $p>2^s$, different
from three and unramified in $F$, with a place of $B$ above it
at which $\ord_v(A)$ is prime to three.
\item There is a point at label $j$ with $T\in\Z[\sqrt2]$ and
$Y=\sqrt[3]{A}$. Every $R(F',S)$-point on any active equation
has $X\in F$.
\item For every other active label $i$ the sets of $R(F',S)$-
and $R(F,S)$-points coincide.
\end{enumerate}
\end{prop}

\begin{proof}
Run through an infinite arithmetic progression of positive
integers $n$ for which
\[
 X=u^n\equiv 1\pmod{d_j q_j^2 c^3\OO_B}.
\]
Every positive multiple of the order of $u$ in the finite
unit group of the quotient works. For each candidate put
\begin{equation}\label{eq:rad}
 A=\frac{c(X^2-a_j)(X^2-b_j)}{X}.
\end{equation}
The unit $X$ and its inverse lie in $\Z[\sqrt2]$. At $q_j$
the first factor in parentheses has valuation one and the
second is a unit, by the congruences modulo $q_j^2$ and $q_j$
respectively. Thus $A\ne0$ and $\ord_v(A)=1$ above $q_j$
in $F$. The polynomial $Z^3-A$ is Eisenstein there and defines
a totally ramified local extension. Since $\zeta\in F$, the
global extension is cyclic cubic.

Above $c$ the first factor has valuation two and the second
is a unit. Hence $A/c^3$ is a unit there. Away from residue
characteristic three adjoining a cube root of a unit is
unramified, as the monic polynomial has invertible discriminant
over the local integer ring. Apply this to $A/c^3$ above $c$.
For each other active marker use Lemma~\ref{lem:avoid} with
the unit $X$. This proves all the ramification conditions
except for the additional large prime.

The quotient $T=(X-1)/d_j$ is integral in $B$ and belongs to
$\Q(\sqrt2)$, hence lies in $\Z[\sqrt2]$. Together with the
chosen integral $Y$ it solves the served equation. There are
two further tests on a candidate.
\begin{enumerate}
\item Require the existence of the large prime in (i).
\item List the $R(F',S)$-points on every active label by
Proposition~\ref{prop:list}. Reject the candidate if any listed
point has $X\notin F$.
\end{enumerate}
The first test terminates by factoring the ideal of $A$ and
checking the finitely many primes in its support. The second
uses an effective list for each individual extension even
though there are infinitely many candidates.

We prove that some candidate passes. First the classes of
\eqref{eq:rad} in $B^\times/B^{\times3}$ form an infinite set.
Otherwise, for a fixed representative $r$ occurring infinitely
often, write $A=rz^3$. Then
\[
 r X z^3=cg_j(X)
\]
has infinitely many solutions with $X$ a unit and $z$ integral
outside a fixed finite set, because $A$ is integral and $r$ is
fixed. The $X$ are distinct since $u$ has infinite order.
The curve becomes isomorphic to \eqref{eq:cmodel} over an
algebraic closure by scaling $z$. It has genus three. Siegel's
theorem \cite{Siegel} gives a contradiction. One could also
use the fixed-field finiteness of projective points in genus
three in this argument.

Only finitely many of these classes fail the first test.
Indeed let $U$ be the finite set of places of $B$ over primes
at most $2^s$, over three or over primes ramified in $F$.
If the test fails, the ideal of $A$ outside $U$ is a cube,
say $\mathfrak a^3$. The class of $\mathfrak a$ is in the
finite three-torsion of the localized class group. For a
fixed such class, the ratio of two possible $A$ is a cube
times a localized unit. The units modulo cubes form a finite
group. This establishes the finiteness claim.

The kernel of $B^\times/B^{\times3}\to F^\times/F^{\times3}$
is finite. By Kummer theory \cite{Neukirch}, each one-dimensional
subspace in the kernel corresponds to a cyclic cubic subfield
of $F$ over $B$, and there are only finitely many intermediate
fields of a finite separable extension. Thus infinitely many
distinct classes survive in $F^\times/F^{\times3}$, and
infinitely many distinct fields $F'$ occur since each line has
only two nonzero vectors.

For the second test, a failure gives a cubic point of one of
our curves over $F$ with $X\notin F$. The field $F$ is fixed
while we search and remains unramified at $c$. By
Lemma~\ref{lem:cgeom} each active label contributes only
finitely many exceptional points. Each point generates the
failed candidate extension over $F$. The finite union of these
finite lists thus cannot reject all the remaining fields.
This proves termination without an algorithm for the exceptional
lists themselves.

Finally consider another active label $i$. At any point over
$R(F',S)$ the second test gives $X\in F$, hence $T\in F$.
At each place over $q_j$, Lemma~\ref{lem:avoid} makes
$cg_i(X)/X$ a unit. If $Y$ were new, it would generate $F'/F$
as a cube root of this unit. The extension would be unramified
at those places, contradicting total ramification. All
coordinates are therefore old, and integrality descends.
\end{proof}

\begin{remark}
The role of $q_j$ differs from the role of the prime $p>2^s$.
The first is chosen when the equation is introduced, before
it is known whether the label will ever be served. The second
is chosen when the extension actually occurs. There is no
computable bound in this proof on the waiting time in terms
of $q_j$. Requiring only ramification at the old marker would
not give the uniform height cutoff used below.
\end{remark}

\section{Height bounds from a late ramified prime}\label{height}

We record the height argument in a form that will also apply
to the quadratic tower. The usual Northcott property of certain
infinite extensions has been studied, for example, by Bombieri
and Zannier \cite{BZ}. Here we will need the bound to locate
a particular finite layer and to work effectively in subfields.

\begin{lem}\label{lem:height}
Let $B$ be a number field, let $r$ be prime and let
\[
 B=F_0\subset F_1\subset\cdots,\quad [F_s:F_{s-1}]=r,
 \quad L=\bigcup_{s\ge0}F_s.
\]
Assume $F_s/B$ is abelian. For each $s\ge1$ suppose that a
rational prime $p>2^s$ unramified in $F_{s-1}$ has a place
$v_0$ of $B$ above it such that $F_s/F_{s-1}$ is totally
ramified over a place above $v_0$. Then for
$\alpha\in F_s\setminus F_{s-1}$,
\[
 2^{s/(r[B:\Q])}<p^{1/(r[B:\Q])}\le2H(\alpha)^2 .
\]
An effective tower with these properties gives decidable
membership and effective Northcott for $L$.
\end{lem}

\begin{proof}
In $F_s/B$ the inertia subgroup above $v_0$ lies in
$\Gal(F_s/F_{s-1})$ because the preceding layer is unramified.
It equals that group by total ramification. Inertia subgroups
over the different places above $v_0$ are conjugate and hence
identical by abelianness. Choose one nonidentity element
$\sigma$ of this cyclic group. It moves $\alpha$. At every
$v\mid v_0$ it fixes the place and acts trivially on the
residue field. The absolute ramification index at $v$ is $r$.
For $\alpha$ integral at $v$ this gives the bound
$|\alpha-\sigma\alpha|_v\le p^{-1/r}$. In the opposite case
apply it to $\alpha^{-1}$ and multiply back. The uniform
inequality is
\[
 |\alpha-\sigma\alpha|_v\le
 p^{-1/r}\max(1,|\alpha|_v)\max(1,|\sigma\alpha|_v).
\]
At the other finite places discard the factor $p^{-1/r}$ and
use the ultrametric inequality. At infinite places use the
factor two instead. In the product formula for the nonzero
difference the total weight over $v_0$ is
\[
 \frac{[B_{v_0}:\Q_p]}{[B:\Q]}\ \ge\ \frac1{[B:\Q]} .
\]
The two heights in the resulting product are equal, which
gives the claimed inequality.

For a rational height bound $A\ge1$ take an integer $s_0$
with $2^{s_0}>(2A^2)^{r[B:\Q]}$. All elements of $L$ of
height at most $A$ lie in $F_{s_0}$. The enumeration described
in Section~\ref{conventions} now terminates in this layer. For
membership of a given algebraic number use any computable
rational upper bound for its height and test membership in
the corresponding finite layer.
\end{proof}

\section{The enumeration and its trace}\label{enumeration}

\begin{proof}[Proof of Theorem~\ref{main:a}]
Fix an enumeration of $W$, permitting arbitrary delays and
repetitions. Introduce labels in order, one per round. Label
$2i$ is designated for the output equation $D_i$ and becomes
eligible for service as soon as it has been introduced and
$i$ has occurred in the enumeration. Every odd label becomes
eligible on introduction. One can simulate successively longer
finite prefixes of the enumeration, keep the list of all
previously seen values and place newly eligible labels in a
queue in a fixed order. A label placed in the queue is never
placed there again. Serve at most one label per round by
taking the oldest member if there is one.

Use Lemma~\ref{lem:select} for each introduction and
Proposition~\ref{prop:cstep} for each service, with $s$ the
number of actual services counting the current one. All
rounds terminate. In particular an equation can be computed
from its index without waiting for its own enumeration event.
Every eligible label is eventually served since there are
only finitely many earlier queue entries. The odd labels
guarantee infinitely many steps independently of $W$.

Each step adjoins a cube root of an element of $B$ and has
degree three. Since $\zeta\in B$, the successive radical
classes are independent over $B$ and the finite Galois
groups over $B$ are products of independent cyclic groups
of order three. The union $K$ has the asserted product
Galois group by passage to the inverse limit. The primes of
Proposition~\ref{prop:cstep}(i) verify Lemma~\ref{lem:height}
for $r=3$, proving the effectivity assertions. The tower
remains unramified at $c$ in every finite layer, so $K$
contains no cube root of $c$. Lemma~\ref{lem:cgeom} and
Proposition~\ref{prop:local} give (i) and (ii).

At its introduction every equation is empty over the largest
ring of the current layer. Before its service the set stays
empty by Proposition~\ref{prop:cstep}(iii). At service, if
it occurs, the new set is finite by Proposition~\ref{prop:list}
and includes the specified full integral point. It never
changes thereafter. By \eqref{eq:direct} this accounts for
every point over $R(K,S)$. The desired trace and finiteness
over every intermediate ring follow by inclusion. In (iv) the
positive point lies in $B(\sqrt[3]{A})$, cyclic cubic over
$B$ by its valuation at the reserved prime.
\end{proof}

There is a useful refinement about the finite group of
solutions contributed by one step. Denote by $r_s$ the
chosen cube root at step $s$ and by $F_{s-1}$ the preceding
layer. If the served label is $j$, all points at this label
in the final upper ring have
\begin{equation}\label{eq:sign}
 T\in F_{s-1},\quad Y^3\in F_{s-1},\quad
 Y\in F_{s-1}(r_s)\setminus F_{s-1}.
\end{equation}
The first two assertions are the second test and the
equation. For the last assertion, descent of integrality
would contradict emptiness just before service. Thus any
automorphism fixing $F_{s-1}$ and sending $r_s$ to $\zeta r_s$
moves the $Y$-coordinate of every such point. This is
stronger than saying it moves the constructed witness. We
will need precisely this quantifier in the selection of
subfields.

\part{A quartic sequence with almost all denominators}\label{partquad}

\section{The genus-two model and its cubic labels}\label{labels}

We now turn to Theorem~\ref{main:c}. In this part the base of
the radical construction is $\Q$, all radicals are positive real
square roots, and the active label $l$ is monitored over a
field that also contains a prescribed auxiliary number field
$E_l$. The same label can be served infinitely often. This
requires a different obstruction argument. A prime reserved in
advance for total ramification can no longer be expected to
stay unramified in the upper field after the first positive step.

\subsection{Geometry of the equation}

For integers $m,c>0$ put
\begin{align}
 f_m(x)&=x^3-mx^2-(m+3)x-1,\qquad
       \Delta_m=m^2+3m+9, \label{eq:shanks}\\
 P_{m,c}(U,Y)&=Y^2+2c^2U^3Y+mc^3U^4+(m+3)c^2U^2+c .
 \label{eq:qmodel}
\end{align}
The cyclic cubics \eqref{eq:shanks} are the simplest cubics of
Shanks \cite{Shanks}. The form of \eqref{eq:qmodel} is used in
Zhu \cite{ZhuQuartic}. Our choices of $m,c$ below are separate
from the polynomial labels of that preprint. The integral change
of coordinate
\[
  z=Y+c^2 U^3
\]
identifies $P_{m,c}=0$ over any ring with the affine equation
\begin{equation}\label{eq:sextic}
  z^2=c f_m(cU^2).
\end{equation}
The leading term $c^4U^6$ cancels when one expands the square
and returns to $Y$, giving total degree four in $U,Y$.

\begin{lem}\label{lem:quarticproperties}
For $m,c>0$ the affine equation \eqref{eq:qmodel} in
characteristic zero is smooth and geometrically integral. Its
complete nonsingular model has genus two. The plane closure in
$U,Y$ is singular at infinity. Over a number field with a fixed
finite localization, all affine integral solutions can be
listed effectively. Outside finitely many exceptions, the
quadratic integral points over this number field have their
$U$-coordinate in the number field.
\end{lem}

\begin{proof}
The cubic has discriminant $\Delta_m^2\ne0$, by expansion, and
zero is not a root. Hence the right side of \eqref{eq:sextic}
is a separable sextic. The derivative in $z$ and then the
derivative in $U$ give smoothness, and a squarefree nonconstant
polynomial is not a square over the algebraic closure of the
constant field in the rational function field. The double cover
is branched at exactly six geometric points. Riemann--Hurwitz
gives genus two. The line at infinity in the plane closure of
\eqref{eq:qmodel} cuts out
\[
 c^2U^3(2Y+mcU)=0.
\]
At $[0:1:0]$ all the first partials of the homogenization
vanish, exhibiting the singularity. In the chart $Y=1$ the
lowest degree terms include the double tangent $Z^2$ and the
nonzero cubic $2c^2U^3$ along that tangent, giving an ordinary
cusp in characteristic zero.

Use \cite{BEG} for the effective list in the hyperelliptic
equation of degree six and exponent two. The leading coefficient
is $c^4$, so the final assertion follows from
Proposition~\ref{prop:hyper}.
\end{proof}

\subsection{Background fields and denominators}

Choose an effective increasing sequence of finite normal
extensions
\[
  \Q=E_0\subseteq E_1\subseteq\cdots,\qquad
  \bigcup_{l\ge0}E_l=\Qb .
\]
For example, enumerate monic irreducible polynomials over $\Q$
and take successive composita of splitting fields. Let $T_l$ be
the first $l$ rational primes, with $T_0=\varnothing$. We will
have a multiquadratic tower
\[
 F_0=\Q,\qquad F_{k+1}=F_k(r_k),\qquad
             r_k=\sqrt{a_k},\quad a_k\in\Z_{>0}.
\]
The index convention now starts with step $k=0$. A label $l$
once introduced is monitored at round $k\ge l$ over
\[
  J_l=E_l F_k .
\]
When a specific round matters we write $J_{l,k}$. These fields
are all normal over $\Q$. At that round the allowed primes for
label $l$ are $T_l$ together with those already admitted to a
common denominator set. A newly introduced curve is activated
only after the next block of primes has been decided. Until then
there is no requirement on its point list, beyond a reservation
ensuring the initial list will be empty.

\subsection{Independent ramification of the cubic labels}

Let $H_m$ be the splitting field of $f_m$. Neither 1 nor
$-1$ is a root for $m>0$, and a rational root would have to be
one of these. The square discriminant therefore implies that
$H_m$ is cyclic of degree three. To assign different labels
we use a simple prime divisor of $\Delta_m$.

\begin{lem}\label{lem:markerQ}
One can choose $m_l>0$ effectively as the labels are introduced
so that, for all $l\ne i$ and every finite multiquadratic
extension $D/\Q$,
\[
 H_{m_l}\not\subseteq E_l H_{m_i}D .
\]
\end{lem}
\begin{proof}
At index $l$ choose a new prime $b_l>3$ congruent to one
modulo three, unramified in $E_l$ and dividing none of the
earlier $\Delta_{m_i}$. Such primes exist by Dirichlet's
theorem. The discriminant of $m^2+3m+9$ as a polynomial in
$m$ is $-27$, a nonzero square modulo $b_l$, since that prime
splits in $\Q(\sqrt{-3})$. Choose a root modulo $b_l$ and a
lift that is not a root modulo $b_l^2$. Simultaneously require
$m_l\equiv0\bmod b_i$ at all earlier markers. Thus
\[
 b_l\parallel\Delta_{m_l},\qquad
 b_l\nmid\Delta_{m_i}\quad(i\ne l),
\]
where the second condition for future labels follows by their
congruence to zero. These conditions are compatible by the
Chinese remainder theorem.

After translating the argument of $f_m$ by $m/3$ we obtain
\[
 f_m(x+m/3)=x^3-\frac{\Delta_m}{3}x
              -\frac{(2m+3)\Delta_m}{27}.
\]
The factor $2m_l+3$ is nonzero modulo $b_l$ since the root
of $\Delta_m$ there is simple. This shifted polynomial is
Eisenstein over $\Q_{b_l}$. In particular $H_{m_l}$ ramifies
at $b_l$. The field $E_l H_{m_i}$ is unramified there for
$i\ne l$, so cannot contain $H_{m_l}$. Adjoining $D$ to
$E_l H_{m_i}$ increases its degree by a power of two.
The missing cyclic cubic still has relative degree three and
cannot be acquired in that extension.
\end{proof}

The condition with $E_l$ on the right is asymmetric in $l,i$.
This permits the $E_l$ to exhaust the algebraic closure. A
fixed earlier cubic will eventually be contained in a later
background field. The construction only needs the cubic of the
label being protected to remain independent over its \emph{own}
background field and the cubic used to serve a different label.

\subsection{Starting a new curve with an empty list}

Suppose all primes through an integer $x_k$ have already been
decided. After choosing $m_k$ choose $c_k$ a rational prime
larger than $x_k$ and three, outside $T_k$ and unramified in
$E_k F_k H_{m_k}$. It will be reserved permanently outside the
common set of denominators. Use \eqref{eq:qmodel} with
$m=m_k,c=c_k$ for the curve $C_k$.

\begin{lem}\label{lem:initial}
Over $J_k=E_kF_k$ the curve $C_k$ has no point integral at
a place above $c_k$. In particular its list is empty with any
allowed finite denominator set avoiding $c_k$.
\end{lem}
\begin{proof}
If $U$ is integral there, $f_{m_k}(c_k U^2)$ is congruent
to $-1$ modulo that place. The right side of
\eqref{eq:sextic} has valuation one because $c_k$ is unramified.
It cannot be a square.
\end{proof}

This initial obstruction is allowed to disappear later. It
would be incompatible with the infinite list of integral
witnesses in the final upper field if it persisted throughout
the construction. The task after activation is to make sure
that only prescribed steps can add points.

\section{A sieve with a uniform support bound}\label{sieve}

The next step will require arbitrarily large polynomial values
with a bounded number of prime factors after removing prescribed
simple divisors. Sharp sieve constants are unnecessary. We give
the elementary lower bound we use, so the only prime distribution
estimate in this step is Mertens' theorem. The argument is
a version of Brun's combinatorial sieve, for which see
\cite{HR}. The uniformity required is a bound for the number
of prime factors, with no uniform lower bound on how soon a
suitable integer appears.

\begin{lem}\label{lem:sieve}
There is an absolute computable integer $b_*$ such that if
$G\in\Z[t]$ has degree six, positive leading coefficient and
no fixed prime divisor, then $G(t)>0$ has at most $b_*$
prime factors counted with multiplicity for infinitely many
positive integers $t$.
\end{lem}

\begin{proof}
For each prime $p$ let $\nu(p)$ be the number of roots of
$G$ modulo $p$. Then
\[
 0\le \nu(p)\le6,\qquad \nu(p)<p .
\]
Indeed a polynomial identically zero modulo $p$ would give a
fixed prime divisor. For squarefree $d$ put
$\nu(d)=\prod_{p\mid d}\nu(p)$. The number of integers
$X<t\le2X$ with $d\mid G(t)$ is
\begin{equation}\label{eq:sievebasic}
 X\nu(d)/d+O(\nu(d))
\end{equation}
by the Chinese remainder theorem, with absolute error at most
$\nu(d)$ for integral $X$.

Choose a fixed $z_0>20$ large enough that
$\sum_{y<p\le y^2}1/p\le2$ for all $y\ge z_0$.
Such a threshold exists by Mertens' theorem \cite{Mertens}.
Its value is not used in $b_*$. For large $z$ successively
group primes into intervals
\[
 I_j=(z^{2^{-j-1}},z^{2^{-j}}],\qquad 0\le j<J,
\]
stopping when the remaining upper bound is in $[z_0,z_0^2)$.
Use the remaining primes as a single small block, whose product
is bounded by a constant independent of $X,z,G$. For
$\delta_p=\nu(p)/p$ and each $I_j$,
\[
 \sum_{p\in I_j}\delta_p\le12,\qquad
 V_j=\prod_{p\in I_j}(1-\delta_p)\ge e^{-24}.
\]
The product bound follows from $\delta_p<1/2$ and
$\log(1-\delta_p)\ge-2\delta_p$.

Write $m_j=2(M+j)$ for a fixed positive integer $M$ to be
chosen. For each $t$ let $a_j(t)$ be the number of primes in
$I_j$ dividing $G(t)$, let $I_j^*(t)$ be the indicator of
$a_j(t)=0$, and define
\[
 U_j(t)=\sum_{k=0}^{m_j}(-1)^k\binom{a_j(t)}k,\qquad
 B_j(t)=\binom{a_j(t)}{m_j+1}.
\]
Even and odd truncations of inclusion-exclusion give
\[
  0\le I_j^*\le U_j,\qquad U_j-I_j^*\le B_j.
\]
For example when $a_j>0$ the alternating sum equals
$\binom{a_j-1}{m_j}$ with the convention that a binomial
coefficient beyond the range is zero. Telescoping the
difference of two products gives the pointwise lower bound
\[
 \prod_j I_j^*\ \ge\ \prod_j U_j-\sum_j B_j\prod_{k\ne j}U_k .
\]
Multiply both sides by the exact avoidance indicator for the
small block.

Expand the right side as a linear combination of indicators
of divisibility by squarefree integers $d$. In its average
over the interval replace each such indicator first by its
main term $\nu(d)/d$. This is precisely expectation under
independent Bernoulli variables for the primes with success
probabilities $\delta_p$. Denote expectation by $\mathbb E$.
The small block contributes the positive product $V_{\rm sm}$
of the corresponding $1-\delta_p$. The other blocks are
independent, with
\[
 \mathbb E U_j\ge V_j,\qquad
 \mathbb E B_j\le \frac{12^{m_j+1}}{(m_j+1)!}.
\]
Thus the total main term in the sum over $t$ is at least
\[
 X V_{\rm sm}\prod_j\mathbb E U_j
 \left(1-e^{24}\sum_{j\ge0}
                 \frac{12^{2(M+j)+1}}{(2(M+j)+1)!}\right).
\]
Take $M=100$. For example, $n!\ge(n/e)^n$ and $e<3$
give $12^n/n!\le(36/201)^n$ for $n\ge201$,
so the parentheses exceed $1/2$. The main term is therefore
at least $\tfrac12 X\prod_{p\le z}(1-\nu(p)/p)$.
It is $\gg X/(\log z)^{12}$ by Mertens' theorem and the
same logarithmic inequality outside the small primes.

To control the remainders put
\[
 C_*=\sum_{j\ge0}(2(M+j)+1)2^{-j}=4M+6 .
\]
Every $d$ in the expansion is at most a fixed constant times
$z^{C_*}$, by the support of each truncation. Its coefficient
has absolute value at most $1+J$, since each subset of primes
occurs at most once in each product. Use
$z=X^{1/(8C_*)}$. Then $J=O(\log\log X)$ and, from
\eqref{eq:sievebasic} and $\nu(d)\le d$, the error is
\[
 \ll (1+J)\sum_{d\ll X^{1/8}}d
 \ll (1+\log\log X)X^{1/4}.
\]
The implied constants may depend on the fixed small block.
The main term dominates for large $X$. There are thus integers
$t$ in arbitrarily large intervals with no prime divisor of
$G(t)$ at most $z$. For fixed $G$ and large $X$ one has
$0<G(t)\le X^7$ on the interval. Taking logarithms gives
the assertion with $b_*=56 C_*$.
\end{proof}

The argument tolerates reducible $G$. This is useful because
after imposing a long list of local conditions the polynomial
may be inconvenient to factor. We need only check its degree,
leading sign and the absence of a fixed prime divisor.

\section{A quadratic step with controlled ramification}\label{qstep}

At round $k$ the labels $0,\ldots,k$ have been chosen. Let
$P$ be a finite set of admitted primes, and write
$\cS_l=P\cup T_l$. In this section $P$ is fixed during the
search. Assume the new label has just been activated as in
Lemma~\ref{lem:initial}. The following result also works
without the initial emptiness assumption.

\begin{prop}\label{prop:qstep}
For any $i\le k$ one can effectively choose a positive
integer $a_k$ with at most $k+b_*+2$ distinct prime factors
such that the following hold, with $r_k=\sqrt{a_k}$.
\begin{enumerate}[label=(\roman*)]
\item A prime $p_k>2^{k+1}$ unramified in $E_kF_k$ and absent
from every earlier radicand has valuation one in $a_k$.
\item No $C_l$ with $l\ne i$ and $l\le k$ acquires new points
on passing from $R(J_l,\cS_l)$ to $R(J_l(r_k),\cS_l)$.
\item The points acquired by $C_i$ form a nonempty finite set,
containing one with $U=t$ an ordinary integer and $z=r_k$
in the coordinates of \eqref{eq:sextic}. Every acquired point has
\[
 U\in J_i,\qquad z\in J_i(r_k)\setminus J_i .
\]
\end{enumerate}
\end{prop}

\begin{proof}
For each $l\ne i$, $l\le k$, choose a different prime $q_l>3$
splitting completely in
\[
 E_l F_k H_{m_i}(\sqrt{c_i})
\]
and inert in $H_{m_l}$. We avoid all active $c_l$, all active
cubic discriminants and the ramified primes of the fields
under consideration. Lemma~\ref{lem:markerQ} shows that the
cyclic cubic $H_{m_l}$ intersects the displayed field trivially.
Both fields are normal, so the indicated Frobenius conditions
are compatible in their compositum. Chebotarev furnishes
the required primes. Here the $q_l$ are temporary, chosen
again at a later step even if the set of active labels has
changed little.

Choose a further prime $p_k$ as in (i), different from the
$q_l$, splitting completely in
$E_k F_k H_{m_i}(\sqrt{c_i})$ and avoiding the same exclusions.
This can be done with any additional finite set of primes
forbidden. At every chosen prime the three distinct roots
of $f_{m_i}$ are nonzero with product one, so at least one
is a square. As $c_i$ is a square there, the polynomial
\[
 g(t)=f_{m_i}(c_i t^2)
\]
has a simple root at each chosen prime. The derivative is
nonzero at the selected root because the argument is nonzero,
the prime is odd and the cubic roots are simple.

Put $Q=p_k\prod_{l\ne i,\,l\le k}q_l$. At each prime factor
of $Q$ exactly one of the lifts of the chosen root is still
a root modulo its square. Use the other lifts and the Chinese
remainder theorem to find $t_0$ modulo $Q^2$ with
\[
 \ord_p g(t_0)=1\qquad(p\mid Q).
\]
The polynomial $G(v)=g(t_0+Q^2v)/Q$ has integer coefficients,
degree six and positive leading coefficient. At primes dividing
$Q$ it reduces to a nonzero constant. At any other prime choose
$v$ making $t_0+Q^2v$ zero modulo that prime, so that the
numerator is congruent to $-1$. This proves absence of a
fixed prime divisor.

Take a large positive $v$ supplied by Lemma~\ref{lem:sieve}
and put
\[
 t=t_0+Q^2v,\qquad a_k=c_i g(t)=c_i QG(v)>0.
\]
There are at most $k+1$ primes from $Q$, one further prime
$c_i$ and at most $b_*$ others, as required. Each prime of
$Q$ has valuation exactly one in $a_k$. The pair $U=t$,
$z=r_k$ gives an integral point on $C_i$, new by the
ramification at $p_k$. To use this candidate we still need
a test on the first coordinates.

For each active $l$ list the points of $C_l$ over
$R(J_l(r_k),\cS_l)$ by Lemma~\ref{lem:quarticproperties}.
Reject the candidate if any point has $U\notin J_l$.
On rejection choose a fresh $p_k$ avoiding the supports
of all rejected radicands and repeat. For each $l$ this
gives distinct quadratic extensions of $J_l$ on successive
attempts. In fact the new prime is unramified in $E_kF_k$
and thus in $J_l$, and is odd and absent from all earlier
attempts. At places above it those attempts give unramified
extensions whereas the new extension is ramified.
By Proposition~\ref{prop:hyper} only finitely many attempts
can fail for a fixed $l$. The candidate search therefore
terminates, since the active set is finite.

Take an accepted candidate and let $l\ne i$ be active.
Suppose a point with old $U\in J_l$ has new $z$. At any
place of $J_l$ over $q_l$, the completion is $\Q_{q_l}$ and
the reduction of $f_{m_l}$ is irreducible since $q_l$ is inert
in its cyclic cubic splitting field and avoids the discriminant.
If $U$ is integral there then
\[
 \ord_v\big(c_l f_{m_l}(c_lU^2)\big)=0 .
\]
For $\ord_v(U)<0$ the leading term uniquely has smallest
valuation and the same expression has valuation $6\ord_v(U)$.
In both cases this valuation is even. But a new square root
in $J_l(r_k)$ of an element of $J_l$ has square in
$a_k J_l^{\times2}$, which has odd valuation there.
Indeed writing the square root as $\alpha+\beta r_k$ makes
$2\alpha\beta=0$, and newness gives $\beta\ne0$. This is
a contradiction. We have not required that $q_l$ be outside
the denominators.

Finally if $U,z$ are both old so is $Y$, and integrality
outside $\cS_l$ descends. For the served label the same
descent and the first-coordinate test show that every newly
acquired point has new $z$. The list at that step is finite.
\end{proof}

\section{Rank bounds that precede the choice of field}\label{rank}

Before enlarging the admitted set at round $k$ we need an
effective upper bound for the ranks of the Jacobians over the
\emph{next} finite fields. The fields themselves will be chosen
only after we have decided the next block of primes. Following
the rank method in \cite{ZhuAlmost,ZhuCusp}, we use a bound
depending on the number of prime factors of the prospective
radicand. We give details including the dependence of the
finite square-class group on a quadratic extension.

\subsection{Square classes with restricted valuations}

For a number field $M$ and a finite set $V$ of finite places let
\[
 U(M,V)=\{\alpha\in M^\times:
       \ord_v(\alpha)\in2\Z\text{ for all }v\notin V\}
/M^{\times2}.
\]
This is a vector space over $\F_2$. One has
\begin{equation}\label{eq:unitrank}
 \dim U(M,V)\le[M:\Q]+|V|+\dim_{\F_2}\Cl(M)[2].
\end{equation}
For $V=\varnothing$, divide the principal divisor by two and
take the ideal class. Its image lies in $\Cl(M)[2]$ and
the kernel consists of unit classes by the principal ideal
criterion. By Dirichlet's unit theorem the dimension of the
unit classes is at most $[M:\Q]$. For general $V$ the parity
coordinates at the places of $V$ have kernel $U(M,\varnothing)$
and contribute at most $|V|$ more dimensions.

\begin{lem}\label{lem:double}
Let $N/M$ be a quadratic extension unramified outside $V$ at
the finite places, and $V_N$ the places over $V$. Then
\[
   \dim U(N,V_N)\le2\dim U(M,V).
\]
\end{lem}
\begin{proof}
The norm induces a map between these spaces. A class in the
kernel has a representative $a$ with norm $s^2$, $s\in M^\times$.
By Hilbert's Theorem 90, writing $\sigma$ for the nontrivial
automorphism, there is $t\in N^\times$ with
\[
 a/s=t/\sigma(t),\qquad
 a=t^2\,s/\operatorname{Norm}_{N/M}(t).
\]
The class thus comes from $b=s/\operatorname{Norm}_{N/M}(t)$.
At each place outside $V$ the ramification index is one.
The even valuations of $a$ imply even valuations of $b$ there.
Hence the kernel is contained in the image of $U(M,V)$ by
restriction. Both kernel and image dimensions are bounded by
the dimension downstairs.
\end{proof}

\subsection{Application to the Jacobians}

Let $J$ be a fixed number field and $C$ the complete genus-two
curve \eqref{eq:sextic} defined over $J$. Write $A$ for its
Jacobian. We use this notation locally to distinguish a
Jacobian from the background field $J_l$ of a label.

\begin{prop}\label{prop:rank}
Given $J,C$ and a positive integer $b$, one can compute $r$
such that
\[
 \rk A(J(\sqrt a))\le r
\]
for every positive integer $a$ having at most $b$ distinct prime
factors.
\end{prop}
\begin{proof}
Take a finite field $M$ over $J$ splitting the sextic. Over
this field all of $A[2]$ is rational. Indeed the two-torsion
of a genus-two hyperelliptic Jacobian is described by the
even subsets of the six branch points modulo complements, or
by divisor classes of differences of branch points. For the
odd-degree description of the two-descent see \cite{Schaefer},
moving one rational branch point to infinity over $M$.
Alternatively, each pair of distinct branch points defines
a nonzero class of order two by subtracting one from the
other. Twice each branch point is a fiber of the double cover.
The fifteen unordered pairs give distinct classes: equivalence
between two different effective pairs of distinct branch points
would give a moving degree-two divisor, necessarily a fiber
by Riemann--Roch. Such a pair is not a fiber. Here the class
can equally be written as the sum of the two points minus a
fixed fiber. This accounts for the fifteen nonzero elements.
Thus
$A[2]\simeq(\Z/2\Z)^4$ as a Galois module for $M$.

Let $V_0$ include the places over two and all places where the
curve may have bad reduction. A computable superset suffices.
For the integral sextic we can take all places above prime
divisors of two, the leading coefficient and the discriminant.
At other places the two affine charts for the double cover
of the line give a smooth proper model, and the Jacobian
has good reduction. Take $V$ to be $V_0$ together with places
over prime factors of $a$, so
\[
  |V|\le |V_0|+b[M:\Q].
\]
The extension $N=M(\sqrt a)$ is either trivial or quadratic
unramified outside $V$ at the finite places.

By the multiplication-by-two Kummer sequence
\[
 A(N)/2A(N)\ \longrightarrow\
 H^1(N,A[2])\simeq (N^\times/N^{\times2})^4
\]
is injective. At a good place of odd residue characteristic
the multiplication-by-two map on the abelian scheme is finite
\'etale. An $N$-point extends over the local ring by properness,
and the torsor of its halves is unramified. In each of the
four square-class coordinates this means an even valuation,
since a local square class of odd valuation defines a ramified
quadratic extension. Consequently the image is contained in
$U(N,V_N)^4$. Mordell--Weil finite generation bounds the rank
by the dimension of this quotient. The rank over
$J(\sqrt a)$ is at most that over $N$. By \eqref{eq:unitrank}
and Lemma~\ref{lem:double}, the computable integer
\[
 8\big([M:\Q]+|V_0|+b[M:\Q]+\dim_{\F_2}\Cl(M)[2]\big)
\]
works in both cases.
\end{proof}

\subsection{From rank to the number of affine points}

We use uniform Mordell--Lang in the form of Gao, Ge and
K\"uhne \cite[Theorem 1.1$'$]{GGK}. For an irreducible
subvariety of fixed degree in a polarized abelian variety of
fixed dimension, the number of points in a finite-rank subgroup
outside the union of positive-dimensional translates of abelian
subvarieties lying in the given subvariety is bounded by
$C^{1+r}$, where $r$ is the rank and $C$ depends on dimension
and degree. In particular there is an absolute constant $C>1$
such that for a genus-two complete curve over any number field
with Jacobian rank at most $r$,
\begin{equation}\label{eq:GGK}
 \#C_{\rm curve}(J)\le C^{1+r}.
\end{equation}
To see this, when there is a rational point use it for the
embedding in the Jacobian. The curve is a translate of the
theta divisor, of degree two with respect to the principal
polarization. One can equally take a fixed symmetric very ample
multiple of the polarization, giving another absolute degree.
No positive-dimensional translate is contained in the curve,
since that would make the curve itself an elliptic curve.
The relevant subgroup consists of the rational points of
the Jacobian over the field. If the curve has no rational
point the bound is automatic.

All affine points being considered inject into points of the
smooth complete curve. Thus the bound does not depend on how
many denominators we provisionally admit. We do not need a
computable value of $C$. The next section gives explicitly
the order of the choices that avoids such a dependence.

\section{The blocks of denominator primes}\label{blocks}

In this section we finish the construction of $L$ and $\cP$
for Theorem~\ref{main:c}. A block is a finite interval of
rational primes on which we make final admission decisions.
We first describe the timing, then prove the density and
point-set estimates.

\subsection{Order of the choices}

Order the pairs $(i,j)\in\N^2$ by increasing $i+j$, breaking
ties by increasing $i$. Let the $k$-th pair, starting at
$k=0$, prescribe service of label $i$ at round $k$. In
particular $i\le k$, each label is served infinitely often,
and the step corresponding to any given pair is computable.

Start with $x_0=1$, no admitted primes and $F_0=\Q$. At the
beginning of round $k$ the choices through $x_k$ are final.
Denote the admitted primes through that cutoff by $P_k$.
All labels $l<k$ are active. Their current point lists refer to
\[
 R(E_l F_k,P_k\cup T_l).
\]
Perform the following operations in order.
\begin{enumerate}
\item Choose $m_k,c_k$ by Section~\ref{labels}. In particular
$c_k>x_k$ and $c_k\notin T_k$. For all $l\le k$ compute a
common bound $r_k^*$ from Proposition~\ref{prop:rank}, using
$J_l=E_lF_k$ and $b=k+b_*+2$. This bounds the ranks over
$E_lF_{k+1}$ for every eventual choice of the radical in
Proposition~\ref{prop:qstep}.
\item Let $\pi(x)$ denote the prime counting function and put
\[
 B_k=(k+1)(k+2)^{1+r_k^*},\qquad B_{-1}=0.
\]
Choose an integer $x_{k+1}>c_k$ with
\begin{equation}\label{eq:block}
 \min\{h(x_{k+1}),\pi(x_{k+1})\}
 \ \ge\ (k+2)^2\big(2+\pi(x_k)+B_{k-1}+B_k\big).
\end{equation}
Both functions on the left are unbounded and nondecreasing,
so an effective search terminates. The quantities on the
right are known at this time.
\item Provisionally admit all primes in $(x_k,x_{k+1}]$ except
$c_k$. For each $l<k$ list the points of $C_l$ in the
current field $E_lF_k$ after this enlargement, still allowing
$T_l$. For each point not on the former list choose one
rational prime of this block outside $T_l$ where a coordinate
has a pole at some place above it. Withhold that prime. Such
a prime exists by the definitions of the two lists.
\item Make the remaining admissions final, obtaining $P_{k+1}$.
Activate label $k$, which has empty point list by
Lemma~\ref{lem:initial}. Apply Proposition~\ref{prop:qstep}
with $P=P_{k+1}$ to serve the prescribed label. Set
$F_{k+1}=F_k(r_k)$.
\end{enumerate}

For each old label the denominator change preserves its list
exactly. A point on the old list uses only primes already
allowed. A point on the enlarged list that was absent before
has a pole at a withheld prime outside the label's fixed $T_l$.
Every point surviving the final decisions was on the provisional
list, so no other case is possible. The first list for the new
label needs no such comparison. Its initial reservation $c_k$
is sufficient, irrespective of all the other choices in that
block.

The future quadratic step is allowed to depend on the entire
block. Its obstruction primes can be arbitrarily large. By
Proposition~\ref{prop:qstep} we still have the support bound
that went into $r_k^*$. In particular the use of
\eqref{eq:block} does not require any candidate search before
the denominator choices are final.

\subsection{The count at every intermediate cutoff}

Put
\[
  L=\bigcup_k F_k,\qquad \cP=\bigcup_k P_k .
\]
Every prime has a decision after a computably determined finite
number of rounds, and all subsequent rounds preserve it.
The omitted primes include the distinct $c_k$, so their set
is infinite. Let $M(x)$ be the number omitted through $x$.
For all sufficiently large $k$, the number of points on all
old labels over the fields in step 3, even before the
integrality tests, is bounded by
\[
 k C^{1+r_{k-1}^*}\le k(k+1)^{1+r_{k-1}^*}=B_{k-1}.
\]
Indeed the current fields are the extensions for which the
previous round gave its rank estimate. The first inequality
uses \eqref{eq:GGK} and the second holds eventually since
$C$ is fixed. At most one prime was withheld for each point,
and one additional prime was reserved. Thus the omissions
in the block $(x_k,x_{k+1}]$ are at most $1+B_{k-1}$.

For any real $x\in(x_k,x_{k+1}]$ with $k$ sufficiently large,
use the full bounds for both this block and the preceding one.
Every prime through $x_{k-1}$ can be charged without any
assumption about the early rounds. We obtain
\begin{align*}
 M(x)
 &\le \pi(x_{k-1})+(1+B_{k-2})+(1+B_{k-1})\\
 &\le \frac{\min\{h(x_k),\pi(x_k)\}}{(k+1)^2}
 \le \frac{\min\{h(\lfloor x\rfloor),\pi(x)\}}{(k+1)^2}.
\end{align*}
Here we used \eqref{eq:block} in round $k-1$. Thus the
density and little-oh estimates hold for all $x$ tending to
infinity. An estimate proved only along the chosen $x_k$
would not suffice: many omissions might otherwise occur at
the start of a block. The double accounting also removes any
need to know the first round for which $C\le k+1$.

\subsection{The complete list in the upper field}

For $k$ serving $i$, let $\mathcal G_k$ be the finite set gained
by $C_i$ in that service. By Proposition~\ref{prop:qstep}
we have
\begin{align}
 & (t_k,r_k)\in\mathcal G_k \quad\text{in $(U,z)$ coordinates},
   \qquad t_k\in\Z,\label{eq:g1}\\
 & U\in E_iF_k,\qquad
   z\in E_iF_{k+1}\setminus E_iF_k
       \quad\text{throughout }\mathcal G_k .\label{eq:g2}
\end{align}
The shifted $Y=r_k-c_i^2t_k^3$ in \eqref{eq:g1} is an
algebraic integer. In \eqref{eq:g2} the nontrivial automorphism
of the quadratic extension over $E_iF_k$ sends $z$ to $-z$
and $z\ne0$.

\begin{prop}\label{prop:upper}
For every fixed $i$ there is a disjoint union
\[
 C_i(R(E_iL,\cP\cup T_i))
          =\coprod_{k\ {\rm serving}\ i}\mathcal G_k.
\]
In particular $C_i$ has infinitely many distinct
$\OO_L$-points. The field $L$ is computable and effectively
Northcott.
\end{prop}

\begin{proof}
Initial emptiness, protection at every denominator change and
Proposition~\ref{prop:qstep} give the asserted partition at
each finite stage after the label is activated. A point over
the indicated upper ring occurs in a finite stage by
\eqref{eq:direct}, taking the stage at least $i+1$. In
particular it cannot first appear in the limit from the
infinite choice of permissible denominators. The old sets
never lose a point, so disjointness persists in the union.
The witness at each service gives the infinite collection
of integral points.

The valuation of $a_k$ at $p_k$ proves its independence
modulo squares from the earlier radicands, even over $E_kF_k$.
The degrees in the tower over $\Q$ are exactly two, and the
finite layers are multiquadratic. Lemma~\ref{lem:height}
applies with $B=\Q$, $r=2$ and $s=k+1$. This proves both
effectivity assertions.
\end{proof}

We will use the following extra independence. For $i\le s$
the class of each $a_v$ with $v\ge s$ is nonsquare over
$E_i F_v$, because $p_v$ is unramified in that field
and occurs to odd order in $a_v$. Thus the radicals from
$s$ onwards are jointly independent over $E_iF_s$.
Every prescribed simultaneous change of their signs extends
to an automorphism of $E_i L$ fixing $E_iF_s$. An automorphism
of an earlier layer alone would not suffice for this purpose:
it might cease to exist after the background field was
adjoined.

\section{What the two degree bounds accomplish}\label{contrast}

At this point the cubic extension of Theorem~\ref{main:a} and
the quadratic construction for Theorem~\ref{main:c} have each
produced an upper field with controlled point sets. We isolate
the facts about these sets that the next part will use.

\begin{prop}\label{prop:last}
Suppose $F_0$ contains the $r$-th roots of unity for a prime
$r$, and a tower is obtained by adjoining independent roots
$w_s^r\in F_0^\times$ of order $r$. Let $D$ be a fixed set
of indices of steps. Suppose that for a particular equation
every point under consideration over the union is in a group
indexed by some $s\in D$ and generates the new layer over
the immediately preceding layer. Let an automorphism fix the
preceding layer and act nontrivially on $w_s$. Then its fixed
field contains no point of the group indexed by $s$.
\end{prop}
\begin{proof}
If every coordinate were fixed, the field generated by them
together with the preceding layer would be fixed. This would
fix $w_s$, contrary to the hypothesis.
\end{proof}

For the cubic tower this applies by \eqref{eq:sign}, with at
most one nonempty group per output label. For the quadratic
tower it applies over the background field for each label,
by \eqref{eq:g2} and the extra independence above. Even
though the construction of the quadratic group uses $E_i$,
one point of the group is defined over the single quadratic
field $\Q(r_s)$. This leaves freedom to make the desired point
exist already in a smaller integral ring while ruling out
all undesired groups even in a larger localized ring.

It is useful to distinguish the two roles of a degree bound in
these proofs. In the cubic case the geometric input controls
degree-three points relative to a moving finite field. The
designated witness has degree at most six over $\Q$ regardless
of that field. The first control prevents contamination of
other labels, and the second keeps the witness upon passing
to particular subfields. In the quadratic case the analogous
absolute degree is two, and each service gives a new witness
even when the same label has already been served. This is what
will permit a fixed, preassigned sequence of curves to realize
all computably enumerable sets over computable intermediate
fields.

\part{Everywhere split extensions and global selection}\label{partlocal}

\section{Making the omitted radicals locally invisible}\label{split}

This section treats the prime orders two and three together.
In the cubic case the field $B$ already contains the primitive
cube roots of unity. In the quadratic case we take $B=\Q$ and
all radicands are positive. We use $\ell$ for the fixed prime
order, and $v$ for a place of $B$. Write
\[
 L=B(w_s:s\in\N),\qquad w_s^\ell=b_s\in B^\times .
\]
Reindex a tower starting at one if needed. The $b_s$ are
independent in $B^\times/B^{\times\ell}$. Let $\xi\in B$
be a primitive $\ell$-th root of unity. The field generated
by indices strictly below $s$ will be denoted by $L_{<s}$.
All generators and their defining data are computable. We
assume effective Northcott and computability of $L$, as
proved in the preceding parts.

Divide the steps into an infinite computable set $D$ of
distinguished indices and an infinite computable set of
spare indices. Some of the distinguished indices will be
used only to keep both sides of a partition infinite. We
need a fixed subfield $M$ over which each chosen distinguished
radical can be varied independently while remaining locally
available at all places.

\begin{lem}\label{lem:split}
There is a computable subfield $M$ of $L$ containing $B$ such
that
\[
 L=M(w_s:s\in D),\qquad
 \Gal(L/M)=\prod_{s\in D}\langle \xi\rangle
\]
under the action on the displayed roots. The individual
generator at $s$ fixes $L_{<s}$. Every finite subextension of
$L/M$ splits completely at every place of $M$. For each fixed
finite set of distinguished indices and each finite place $v$
of $B$, the corresponding radicals already split at all
places over $v$ of some finite subfield of $M$ containing $B$.
\end{lem}

\begin{proof}
For every pair $(s,v)$, where $s\in D$ and $v$ is a finite
place of $B$, choose two distinct unused spare indices $t,u>s$
with
\begin{equation}\label{eq:local}
 b_t/b_u\in B_v^{\times\ell}.
\end{equation}
The local power-class group is finite. Indeed the valuation
contributes a cyclic quotient of order $\ell$, while on units
all sufficiently deep principal units are $\ell$-th powers
by Hensel's lemma. The assertion is effective even above
$\ell$: after reducing the valuation modulo $\ell$, for a unit
one can test whether a unit solution exists modulo a power
of the maximal ideal of exponent greater than $2\ord_v(\ell)$.
At such a solution the version of Hensel's lemma with a
possibly nonunit derivative applies. Necessity follows by
reduction of an actual root. These facts also follow from
the structure of local fields \cite{Serre}.

Enumerate the pairs effectively without repetition. At each
choice insist that both new indices exceed every previously
chosen spare index. The pigeonhole principle among the
remaining infinite set produces \eqref{eq:local}. This also
makes the assignment decidable on spare indices: run the
choices until the increasing lower bound has passed the given
index. Indices that were skipped can no longer be chosen.

For the pair $(s,v)$ call $t$ attached to $s$, and leave
$u$ free. All unchosen spare indices are free as well. Define
\begin{equation}\label{eq:base}
 M=B\big(w_j\ (j\text{ free}),\
            w_s w_t\ (t\text{ attached to }s)\big).
\end{equation}
The generators in \eqref{eq:base}, together with the distinguished
$w_s$, are an independent radical system. In the direct sum
of the exponent spaces over $\F_\ell$ the change of basis is
\[
 e_t\longmapsto e_s+e_t
\]
for each attached $t$, with the remaining basis vectors fixed.
The inverse replaces the plus by a minus. Both maps send
each finite expression to a finite expression, even though
one distinguished index has infinitely many attached spares.
Kummer theory on finite lists, followed by a directed union,
gives the asserted Galois group. The automorphism
$\sigma_s$ at the $s$-th coordinate multiplies $w_s$ by
$\xi$, multiplies all $w_t$ attached to $s$ by $\xi^{-1}$,
and fixes the other original roots. All its changed indices
are at least $s$.

At the finite place $v$ take the pair from \eqref{eq:local}
and choose $\beta\in B_v$ with $\beta^\ell=b_t/b_u$.
The element
\[
       \frac{w_s w_t}{w_u}\in M
\]
has $\ell$-th power $b_s b_t/b_u$. Dividing this element
locally by $\beta$ gives an $\ell$-th root of $b_s$. The
construction holds at \emph{every} place over $v$. Each finite
list of $s$ requires only a finite list of elements of $M$,
which lie in some finite subfield containing $B$. The same
argument works in each of its completions over $v$. In the
quadratic case positivity gives the assertion at real places.
In the cubic case $B$ contains $\xi$ and has only complex
places. Thus all the radical polynomials for a finite list
split with distinct roots over every completion of $M$.
Independence gives the full product of copies of that completion
after base change. Passing to subextensions proves everywhere
splitting.

For computability first test membership in $L$, then locate
an element of $L$ in a finite original layer. Only finitely
many $\sigma_s$ can act nontrivially on this layer. They
are found from the index assignments, and their actions are
computed by changing the indicated roots. Fixity under all
of them is equivalent to membership in $M$, since the finite
coordinate actions generate a dense subgroup of $\Gal(L/M)$
and every element is in a finite extension. This proves the
claim.
\end{proof}

\begin{remark}
The completions just used are finite extensions of $B_v$.
Fix a place of $L$ over $v$. Inside a local algebraic closure
the extension generated by all $\ell$-th roots of elements of
$B_v^\times$ is finite, by the finiteness of the power-class
group. All our chosen roots embed there. An increasing union
of finite subfields inside this finite extension has eventually
constant local degree. Thus the completion of any intermediate
field containing $B$ is attained at a finite layer for the
chosen place. This observation will also be used in global
descent.
\end{remark}

\section{Subfields and the marked integral rings}\label{marked}

For any $I\subseteq D$ put
\[
       K(I)=M(w_s:s\in I).
\]
We use a marked triple to mean a nested sequence of rings
with the inclusions retained. An isomorphism of triples carries
each of the three rings to its counterpart. When it is over
the base it is the identity on the first ring.

\begin{prop}\label{prop:lattice}
The map $I\mapsto K(I)$ is an order embedding. It takes
arbitrary nonempty intersections to intersections and arbitrary
nonempty unions to composita. Membership in $K(I)$ is Turing
equivalent to membership in $I$ on the computable domain $D$.
If $I$ is computable, $K(I)$ is effectively Northcott.
\end{prop}

\begin{proof}
The subgroup fixing $K(I)$ consists of the coordinate actions
at indices outside $I$. This can be checked on each finite
list of the new basis of Lemma~\ref{lem:split}. In particular
$w_s\in K(I)$ precisely for $s\in I$ among the distinguished
indices, proving reflection of inclusion. A compositum has
exactly the indicated generating set. An element in every
member of a family of such fields must be fixed at each
coordinate omitted by any one of the members. Since the element
lies in a finite layer, this fixes it under the entire product
of these coordinate groups. The intersection assertion follows.

The finite sign tests in Lemma~\ref{lem:split} now use only
the finitely many omitted coordinates meeting a given layer.
They are effective with an oracle for $I$. Conversely membership
of the individual $w_s$ recovers $I$. For a computable $I$,
filtering the height lists for $L$ gives the corresponding
lists for $K(I)$.
\end{proof}

\subsection{Tensoring at a rational prime}

For every rational prime $p$ put $A_p=\OO_M\otimes_\Z\Z_p$.
Tensor products in this section are algebraic tensor products.
In particular for an infinite field they are directed unions,
not inverse limits over powers of $p$. We write
\[
  \mathcal B_p(J)=
   \varinjlim_{J_0\subseteq J,\ |J_0|<\infty}
           \prod_{\gamma\in(\Z/\ell)^{J_0}} A_p ,
\]
where the maps are pullbacks along the coordinate projections.
Equivalently this is the algebra of functions on
$(\Z/\ell)^J$ with values in $A_p$ depending on finitely
many coordinates.

\begin{prop}\label{prop:marked}
For each $p$ there is an isomorphism
\[
 \OO_L\otimes_\Z\Z_p\simeq\mathcal B_p(D)
\]
over $A_p$ identifying $\OO_{K(I)}\otimes_\Z\Z_p$ with
$\mathcal B_p(I)$ for every $I\subseteq D$ simultaneously.
The analogous statement at infinity holds with $\R$ replacing
$\Z_p$. Consequently all the marked triples for which both
$I$ and $D\setminus I$ are infinite are isomorphic over their
common base at each such place.
\end{prop}

\begin{proof}
First work with $M$ and its subfields after tensoring with
$\Q_p$. There are finitely many places $v$ of $B$ above $p$.
For each distinguished $s$ choose a local root of $b_s$ by
the formula in Lemma~\ref{lem:split} in each $v$-component.
These choices give
\[
  \rho_s\in M\otimes_\Q\Q_p,\qquad \rho_s^\ell=b_s\otimes1,
\]
because the idempotent factors of $B\otimes_\Q\Q_p$ separate
the finitely many $v$ and the needed elements of $M$ lie in
a common finite layer for this $s$. Use the same $\rho_s$
for all larger finite lists.

Fix finite $J_0\subset D$ and choose a number field $M_0$
in $M$ containing $B$ and all the finite field data used for
the $\rho_s$, $s\in J_0$. By independence over $M$ these
roots are independent over $M_0$ in the global extension.
Thus $M_0(w_s:s\in J_0)$ has degree $\ell^{|J_0|}$ over
$M_0$. After tensoring with $\Q_p$ the evaluations
\[
        w_s\longmapsto \xi^{\gamma_s}\rho_s,\qquad
             \gamma\in(\Z/\ell)^{J_0}
\]
give the product of that many copies of $M_0\otimes_\Q\Q_p$.
The integral closure of $\Z_p$ in a product of $p$-adic
fields is the product of their valuation rings. For a
number field $N$ this integral closure in $N\otimes_\Q\Q_p$
is precisely $\OO_N\otimes_\Z\Z_p$. Therefore the displayed
evaluations identify the \emph{full} integral orders as well.
This does not require integral generators of the local product
order given by the individual radicals. In particular it
works when $p=\ell$.

Enlarging $M_0$ enlarges each factor by the corresponding
base inclusion. Enlarging $J_0$ gives pullback by restriction
of the coordinate tuple. As the local choices were fixed
initially, all these identifications are compatible. Every
element of $\OO_{K(I)}$ lies in the full order of a number
field of the indicated form with $J_0\subset I$ and $M_0$
sufficiently large. Tensoring commutes with the directed
union, and the inclusions remain injective by flatness.
This proves the asserted simultaneous model. At infinity take
real roots in each real component in the quadratic case and
complex roots in each complex component in the cubic case,
and use the same argument with archimedean completions.

Any two subsets of the countable set $D$ with infinite size
and infinite complement are related by a permutation of $D$.
It gives an isomorphism of the function rings over the base,
carrying the corresponding intermediate rings to each other.
\end{proof}

\begin{cor}\label{cor:mod}
For two such triples there are compatible isomorphisms over
the base of their reductions modulo all positive integers.
They also have isomorphic inverse limits for the
systems of ideals generated by positive integers.
\end{cor}
\begin{proof}
Choose an isomorphism at each rational prime. Reduction
modulo $p^a$ uses
$\Z_p/p^a\Z_p=\Z/p^a\Z$ and commutes with the tensor products.
Use the Chinese remainder theorem for each modulus. The
resulting maps commute with all reduction maps, so also give
the assertion for the inverse limits.
\end{proof}

For localizations at the same set of rational primes the
integral isomorphisms extend by inverting those primes.
There is no identification of the diagonal embeddings of
the global rings in the product of these local rings. Such
an identification would preserve their global traces and
is precisely what the examples below can preclude.

\section{Selection in the cubic tower}\label{cubicchoice}

\begin{proof}[Proof of Theorem~\ref{main:b}]
First run Theorem~\ref{main:a} with $W=\N$. Use its upper
field as $L$. Distinguish each service of an even label and
partition the services of odd labels into three infinite
computable sets. For instance, write an odd label as $2j+1$
and use $j$ modulo three. Two of these sets, denoted by
$D_+$ and $D_-$, are also distinguished and the third is spare.
There is an effective correspondence between service numbers
and served labels, by the terminating construction. Apply
Lemma~\ref{lem:split}. Write $s(i)$ for the service number
of $2i$. It is computable since every label here is served.
Define
\[
 I_A=D_+\cup\{s(i):i\in A\},\qquad K_A=K(I_A).
\]

If $i\in A$, the designated point from
Proposition~\ref{prop:cstep} has $T\in\Z[\sqrt2]$ and
$Y=w_{s(i)}$, so belongs to $\OO_{K_A}^2$.
For $i\notin A$, the automorphism $\sigma_{s(i)}$ of
Lemma~\ref{lem:split} fixes $K_A$ pointwise and acts
nontrivially on $w_{s(i)}$ while fixing the entire preceding
layer. By \eqref{eq:sign} and Proposition~\ref{prop:last}
it moves every point of the equation in $R(L,S)$. In particular
none is defined over $R(K_A,S)$. Finiteness follows from
finiteness of the point set in $R(L,S)$ even for $i\in A$.
The point at infinity remains unique over $K_A$ because it
is unique over $L$. The order and degree assertions follow
from Proposition~\ref{prop:lattice} using the fixed dummy
sets $D_+,D_-$. Both $I_A$ and its complement in $D$ are
infinite, so Proposition~\ref{prop:marked} applies.

For the last assertion run Theorem~\ref{main:a} with $W$
the halting set. Now only genuinely served even labels give
distinguished service numbers of the output type. Their
set $D_0$ is computable as a subset of the service numbers:
simulate to the given service and inspect its label. This
procedure need not decide whether a \emph{given label} is
ever served. Use the same division of the odd labels and the
new base $M$ of Lemma~\ref{lem:split}. The two computable
fields are
\[
 K(D_+),\qquad K(D_+\cup D_0).
\]
An unserved label never has an affine point in the final
upper ring. For each served even label the point lies over
the second field and all points are excluded from the first
by exactly the preceding automorphism argument. The marked
triples are locally isomorphic. This proves all assertions.
\end{proof}

\begin{cor}\label{cor:jumpcompare}
There is a single computable family of plane quartics with
smooth projective closures for which two effectively Northcott
fields with isomorphic marked local integral rings have,
respectively, the identically negative answer and a computably
enumerable complete answer set. This persists throughout the
respective intervals of rings in Theorem~\ref{main:b}.
\end{cor}
\begin{proof}
Take the second pair of the theorem. Each field is computable
inside an effectively Northcott upper field. The same two
extreme traces already hold for all the intervening rings by
the inclusion argument.
\end{proof}

This comparison concerns a specified sequence. It gives no
decision procedure for all integral equations over the first
field. Both fields may have complicated existential theories.
The difference of their traces is nevertheless an obstruction
to a global ring isomorphism. Any isomorphism of rings with
identity fixes the integer coefficients, so it would have to
preserve the answer at each individual index.

\section{Selection after arbitrary finite base change}\label{quadchoice}

\begin{proof}[Proof of Theorem~\ref{main:c}]
Use the field $L$, curves $C_i$ and common denominator set
of Proposition~\ref{prop:upper}. We take the even labels for
output:
\[
    X_n=C_{2n}.
\]
Write $s(i,j)$ for the step assigned to $(i,j)$ in the
diagonal schedule of Section~\ref{blocks}. All $s(2n,j)$
are distinguished. Partition the infinitely many steps on
odd labels into $D_+,D_-$ and spares as before, using the
odd label modulo six. The sets $D_+$ and $D_-$ are also
distinguished. Use Lemma~\ref{lem:split} with $r_s$ in the
role of $w_s$, and let $M$ be its subfield.

More generally take any $I$ containing $D_+$, disjoint from
$D_-$ and containing at most one $s(2n,j)$ for each $n$.
Let $A$ be the indices $n$ for which such a step is retained.
For $i=2n$, the largest ring in which we need to exclude
undesired groups is
\[
    R(E_i K(I),\cP\cup T_i).
\]
It embeds into the upper ring of Proposition~\ref{prop:upper}.
Consider a step $s=s(i,j)$ omitted from $I$. The automorphism
$\sigma_s$ fixes $K(I)$, negates $r_s$ and fixes every
earlier radical. We must also arrange that it fix $E_i$.
All of its changed indices are at least $s$, and by the
independence at the end of Section~\ref{blocks} all radicals
from $s$ onwards are independent over $E_iF_s$. Here
$F_s$ means the quadratic layer \emph{before} step $s$.
Consequently the same signs give an automorphism of $E_iL$
fixing $E_iF_s$. Its restriction to $L$ is the prescribed
one, so it fixes $E_i K(I)$. By \eqref{eq:g2} it negates
the nonzero $z$ at every point of $\mathcal G_s$. No point
of that group occurs in the indicated smaller ring.

There remains at most one group for each $n$, proving
finiteness. When a step is retained, its witness
\eqref{eq:g1} is defined over $\OO_{K(I)}$. Thus we have
the exact trace between the smallest ring and the indicated
largest ring, independently of any intermediate choices.

Take $N(E,T)$ to be the first $n$ with
\[
                 E\subseteq E_{2n},\qquad T\subseteq T_{2n}.
\]
This number exists and is computable. The two chains begin
with $\Q$ and the empty set, so $N(\Q,\varnothing)=0$.
For all $n$ beyond the cutoff the required upper ring embeds
into the one just considered, giving the desired uniformity.

For arbitrary $A$ take
\[
 I_A=D_+\cup\{s(2n,0):n\in A\}.
\]
The lattice assertion follows from Proposition~\ref{prop:lattice}
and the fact that the fixed subset $D_+$ is included in every
$I_A$. Since the distinguished step with second coordinate
zero is computable from $n$, the same proposition gives the
precise membership degree. In a different version, when a
computable enumeration of $A$ is given, include $s(2n,j)$
if and only if the first appearance of $n$ in that enumeration
is at stage $j$. This is a bounded test on the particular
step and retains at most one step per $n$. Hence the set $I$
is computable, uniformly from the enumeration index. This
version does not assert preservation of field operations
on the lattice of enumerable sets.

All conclusions about $\cP$ were proved in
Section~\ref{blocks}. Every output equation has infinitely
many integral points in $L$ by Proposition~\ref{prop:upper}.
The fields $M,L$ are computable, totally real and
multiquadratic over $\Q$, with effective Northcott as in
Lemma~\ref{lem:split} and Proposition~\ref{prop:lattice}.
Both have infinite degree: $M$ contains infinitely many
independent free radicals and infinitely many distinguished
ones remain outside $M$.
\end{proof}

\subsection{Local points in the quadratic construction}

For each $n$ and every place of $K(I)$ the equation $X_n$
has a point over the completion, integral at finite places.
Indeed take the witness \eqref{eq:g1} in $L$ for any service
of the corresponding even label. Choose an extension of the
given place to $L$. By complete splitting the inclusion
identifies the two completions. A global algebraic integer
maps to an integral element there. The infinitely many
witnesses even give infinitely many such local points, since
the map to the completion is injective. This argument is
independent of the chosen $A$.

For the cubic construction we gave a stronger prime-by-prime
assertion over the rational base itself in
Proposition~\ref{prop:local}. That assertion cannot be
inferred for the genus-two construction. At the reserved
prime $c_k$ even the label's original background field
has an obstruction by Lemma~\ref{lem:initial}. The two
local statements refer to different base fields.

\subsection{A common choice of local markings}

In both choices of $I$ used for Theorem~\ref{main:c}, the
sets $D_+$ and $D_-$ ensure the hypotheses of
Proposition~\ref{prop:marked}. Thus for all the resulting
$K(I)$ the triples of full integer rings are locally isomorphic
over the fixed base at all rational primes and at infinity.
In the quadratic construction we can also identify the
field embedding order. Every embedding of $K(I)$ into
$\Qb$ fixes $\Q$ and carries each rational square root to
itself or its negative. Since $K(I)$ is generated by such
roots, every embedding has image $K(I)$ itself. Therefore
an embedding into $K(I')$ exists exactly when $I\subseteq I'$.
In particular the fields in the lattice version are pairwise
nonisomorphic, despite the local identifications. An isomorphism
of their full integer rings would induce one of their
fraction fields and is equally impossible.

\section{Quadratic forms, central simple algebras and norms}\label{descent}

The difference between the local and global traces can be
compared with local-to-global principles that do survive in
the same fields. Write $M\subseteq F\subseteq N\subseteq L$
for any intermediate fields in Lemma~\ref{lem:split}. These
fields can have arbitrary degree over $M$. Begin with a descent
observation about the completions.

\begin{lem}\label{lem:cyl}
Let $F_0\subset F$ be a number field containing $B$ and let
$V$ be a finite set of places of $F_0$. Suppose a condition on
the completion of a finite extension of $F_0$ at a place above
$V$ is preserved under further local extension. Suppose also
that the condition holds in every completion of $N$ over $V$.
Then there is a number field $F_1$ with
$F_0\subseteq F_1\subset F$ (allowing equality at the ends)
such that the condition holds in every completion of $F_1$
above $V$.
\end{lem}

\begin{proof}
Fix $v_0\in V$. The space of extensions of $v_0$ to $F$ is
the inverse limit of the finite sets of places above $v_0$
in its number subfields containing $F_0$. Each transition
map is surjective by extension of places. The space is compact,
and the set prescribed by a fixed place in one finite subfield
is clopen.

For any place $w$ of $F$ over $v_0$, extend it to $N$. The two
completions agree via the inclusion by complete splitting.
By the observation following Lemma~\ref{lem:split}, the completion
of $F$ there is already attained in a finite layer over $F_0$.
The corresponding finite-level condition is therefore true
and continues to hold on the whole cylinder of extensions of
that finite-level place. Finitely many cylinders cover the
space by compactness. Take the compositum of their finite fields
and repeat for each $v_0\in V$. The final compositum works
because local extensions preserve the condition.
\end{proof}

\begin{prop}\label{prop:quadform}
A homogeneous quadratic form over $F$ of rank at least three
has a nontrivial zero over $N$ if and only if it has one
over $F$.
\end{prop}

\begin{proof}
The forward direction is the only issue. If the form has
a nonzero radical, any such vector gives a zero over $F$.
Otherwise diagonalize over a number field $F_0\subseteq F$
containing $B$ and the finitely many required coefficients.
Outside the primes over two and finitely many primes dividing
the diagonal coefficients or their denominators, the reduction
is nonsingular of dimension at least three. It has a nontrivial
zero over the residue field by the finite-field isotropy
theorem, and such a vector is a smooth point. Hensel lifting
gives local isotropy at every such place.

Include also all archimedean places in the finite exceptional
set. The assumed global zero over $N$ gives a zero in each
completion there. Apply Lemma~\ref{lem:cyl} to local isotropy.
Away from the exceptional set isotropy is already available
and persists under extension. The form is now isotropic at
all places of one number field $F_1$ inside $F$. The
Hasse--Minkowski theorem \cite{Lam} gives a global nontrivial
zero over $F_1$.
\end{proof}

The rank assumption is necessary for this descent in the
quadratic construction. If $w_s^2=b_s$ is one of the
distinguished radicals, $X^2-b_sY^2$ has no nontrivial zero
over $M$ and has one over $L$. In that case the argument that
all but finitely many places are already good at one common
number field fails. Infinite-degree splitting supplies local
roots without forcing one global root over $M$.

\begin{prop}\label{prop:brauer}
Restriction $\Br(F)\to\Br(N)$ is injective and preserves the
period and index of each central simple algebra. If $N/F$ is
finite cyclic, then every element of $F^\times$ is a norm
from $N$.
\end{prop}

\begin{proof}
Let $A$ be a central simple algebra over $F$ that becomes a
matrix algebra over $N$. Descend structure constants, the
identity and a basis to a number field $F_0$ containing $B$
inside $F$. Central simplicity descends by the isomorphism
\[
 A\otimes A^{\rm op}\longrightarrow\operatorname{End}(A)
\]
given by left and right multiplication. Indeed the matrix
of this map over $F_0$ is invertible after extension to $F$,
hence invertible over $F_0$. Denote the resulting algebra by
$A_0$. By the Brauer--Hasse--Noether theorem for number fields
its class is trivial locally outside a finite set of places.
At the remaining places use Lemma~\ref{lem:cyl} with the
condition of being a matrix algebra. There is thus a finite
level over $F_0$ in $F$ at which $A_0$ is split at every
place. The same theorem makes it split over that number field,
hence over $F$. This proves injectivity and therefore
preservation of period.

For completeness, period equals index over an algebraic
extension $D$ of $\Q$. Given a class over $D$, descend a
representative to a number field. If the period over $D$ is
$m$, its $m$-fold tensor power is split there, and a splitting
isomorphism uses finitely many coefficients. Enlarge the
number field within $D$ to contain these. At that finite
level the period divides $m$ and is a multiple of $m$ by
restriction. It equals $m$ and so does the index by the
number-field period-index theorem. Index cannot increase
under scalar extension and is divisible by the period.
Thus the index over $D$ is $m$. The facts about central
simple algebras used here are recalled in \cite{GS,Reiner}.

Finally, for $N/F$ finite cyclic and $a\in F^\times$ form the
cyclic algebra for $N/F$, a generator of the Galois group
and the scalar $a$. It becomes split over $N$, hence is split
already over $F$ by injectivity. The cyclic algebra norm
criterion \cite{GS} then implies $a\in\operatorname{Norm}_{N/F}
(N^\times)$.
\end{proof}

\begin{cor}
In Theorems~\ref{main:b} and~\ref{main:c}, all fields $K_A$
give the same answer for isotropy of any fixed form over $M$
of rank at least three, and the same index for any central
simple algebra over $M$. These assertions hold together with
the simultaneous marked local isomorphisms and arbitrary
quartic traces.
\end{cor}
\begin{proof}
Apply Propositions~\ref{prop:quadform} and~\ref{prop:brauer}
to $M\subseteq K_A$. The local isomorphisms used no constraint
on the retained output indices, since the two fixed infinite
sets were reserved separately.
\end{proof}

\section{The complexity of the trace and of the upper ring}\label{computability}

We record the exact recursion-theoretic conclusions of the
construction with infinitely many denominators. The terminology
is standard \cite{Soare}. A set enumerable relative to an oracle
$Z$ is a set output by an algorithm allowed membership queries
to $Z$. Its Turing degree is at most that of the jump $Z'$,
the halting set relative to $Z$. We use the language of rings
with identity. Allowing integer coefficients is equivalent to
using ring terms in this language.

\begin{lem}\label{lem:padding}
There is a computably enumerable complete set $A$ such that,
for a fixed oracle $U$ agreeing with $A$ at every integer at
least $b$, the ordinary halting set reduces to $U$ by one
membership query with known $b$. The analogous assertion
holds for enumeration and halting relative to any oracle $Z$.
\end{lem}
\begin{proof}
Use the pairing function
\[
 \langle e,t\rangle=(e+t)(e+t+1)/2+t .
\]
Let $A$ consist of all $\langle e,t\rangle$ with $e$ a
halting code, independently of $t$. For any $e$ choose $t$
effectively with $\langle e,t\rangle\ge b$. The answer to
that query gives the halting bit. Replacing the simulated
program by one using oracle $Z$ gives the relative assertion.
\end{proof}

\begin{thm}\label{thm:jump}
There is a single computable effectively Northcott field $K$
in Theorem~\ref{main:c} such that for every number field $E$
and finite set $T$ of rational primes the following hold.
\begin{enumerate}
\item For every $\OO_K\subseteq R\subseteq R(EK,\cP\cup T)$,
existence of an $R$-point on the indicated quartics is
undecidable. The reduction from halting uses only equations
whose $R$-point sets are finite, and is uniform in $E,T$.
\item The existential theory of the upper ring
$R(EK,\cP\cup T)$ has Turing degree $\mathbf 0'$.
\end{enumerate}
More generally, for every set $Z\subseteq\N$ one can take
a field of membership degree exactly $\deg_T Z$ and get
degree $\deg_T Z'$ for the existential theory of every such
upper ring. In this case the displayed finite-point instances
give hardness for the relative jump.
\end{thm}

\begin{proof}
Use the first set in Lemma~\ref{lem:padding} in the
enumeration version of Theorem~\ref{main:c}. From $E,T$
compute $N(E,T)$ and pad past that bound. The trace equivalence
and finiteness are both valid for every requested input.
The same equations are existential sentences, so give the
claimed lower bound for the upper ring.

For the upper bound enumerate $EK$ by starting with generators
of $E$ and the computable field $K$ in the common algebraic
closure. One can simply enumerate finite field expressions
and discard undefined ones by exact zero tests. For a resulting
algebraic number $\alpha$, membership in the desired ring is
decided by factoring its principal fractional ideal in
$\Q(\alpha)$ and checking the rational primes of all negative
valuations against the computable $\cP\cup T$. This works
because the sign of each valuation persists in every extending
place. We therefore have an enumeration of the ring in which
the quantifier-free diagram on listed elements is computable.
Searching for witnesses enumerates precisely the true
existential sentences. Their degree is at most $\mathbf 0'$.

For the relative version use two columns of output labels
in Theorem~\ref{main:c}. In the even column encode the padded
halting set relative to $Z$, retaining the step with second
coordinate $j$ just when the index first appears at stage $j$
in the relative enumeration. In the odd column retain the
step with second coordinate zero just when the corresponding
integer belongs to $Z$. Both tests use finitely many
queries to $Z$ for each given step. The omitted-coordinate
tests of Proposition~\ref{prop:lattice} now compute field
membership relative to $Z$. The odd column recovers $Z$ from
membership of the designated roots, proving equality of
degrees. Pad in the even column beyond the cutoff to obtain
hardness. The preceding upper-bound search relativizes to
$Z$, and the desired degree is exactly that of $Z'$.
\end{proof}

\begin{remark}
An arbitrary intermediate ring in this theorem may have no
specified presentation. The reduction to its point problem
still makes sense since the input equations have integer
coefficients and the answer is a well-defined truth value.
The upper bound on existential theory is stated for the upper
ring, where the membership test on the field enumeration is
available. The same upper bound holds for any intermediate
ring effectively enumerable in the same oracle.
\end{remark}

\section{A polynomial parameter for finite localizations}\label{polynomial}

We now give a separate application of the subfield argument.
The parameter of the genus-two curve in Part~\ref{partquad}
was chosen by a finite search involving all the earlier stages.
In particular the proof imposed no polynomial dependence on
the input index. With only finitely many denominators we can
use a polynomial assignment from a construction of Zhu.
We specify the external input precisely since the way the
solution sets arise, and not only their cardinalities, is
needed for the following argument.

\subsection{The preprint input}

For this section use the simultaneous multiquadratic field
and extension steps of Zhu \cite[Theorem 4.1 and its proof,
pp.~10--13]{ZhuQuartic}, version 1. There is a single tower
with union $L^{\rm pol}$ of the form
\[
  L^{\rm pol}=\Q(r_s:s\ge0),\qquad r_s^2=a_s\in\Z_{>0},
\]
with computably recognizable extension steps. Its radicals
are independent. It is computable and effectively Northcott.
There is an effective entry for each number field $E$ and
finite set $S$ of its finite places, fixing the auxiliary
arity parameter in that theorem to four. Let
$\OO_{EL^{\rm pol},S}$ denote integrality away from all
places lying above $S$. In the notation of this paper, the
plane equation at an input is
\[
  P_{m,c(m)}(U,Y)=0,\qquad
  c(m)=3\prod_{\nu=1}^8(m^2+\nu^2).
\]
The entry has an integer polynomial $m=m_{E,S}(j,e)$ of
program and input. For the first entry it is
\[
 m_{\Q,\varnothing}(j,e)=3001+147\big((j+e)^2+j\big)^2 .
\]
The construction uses labels of the form
$M_i+H_i(h_i+(j+e)^2+j)^2$ for the other entries.
Here $M_i,H_i,h_i$ are fixed for the entry. All these data
are supplied by the cited construction. We use the following
features of its plane row.
\begin{enumerate}
\item Each distinct output of program $j$ on input $e$ at
this entry is served at one step $s$. The new points over
$\OO_{EL^{\rm pol},S}$ contributed there form a nonempty
finite group. Every point occurs in exactly one such group.
An explicit representative in $(U,z)$ coordinates is
\[
        U=t_s\in\Z,\qquad z=r_s .
\]
The step, entry, program, input and served output are
recoverable from the construction, with effective search
for a step once its output is known to occur.
\item At that step every new point on the plane curve has
\[
 U\in E L^{\rm pol}_{<s},\qquad
 z\in E L^{\rm pol}_{<s}(r_s)\setminus E L^{\rm pol}_{<s}.
\]
Indeed the test (i) on p.~11 of \cite{ZhuQuartic} excludes
a new first coordinate. An old $z$ would also have given
an old $Y$ and hence an old point by descent of valuations.
The protection of other labels in that proof is needed
here to identify every point of the output group.
\item At step $s$ and every later step the new radical
gives a quadratic extension even after adjoining $E$ to
the preceding field. This is the fresh prime condition for
an active entry in the cited proof. It implies independence
of the tail over $E L^{\rm pol}_{<s}$ by the same argument
as at the end of Section~\ref{blocks}.
\end{enumerate}
We take the field construction of that preprint as an input
for this section only. An existence theorem giving a
different upper field for every $E,S$, or a partition
without the coordinate and independence properties, would
not supply these data.

\subsection{Selection with a common sequence of polynomial rules}

\begin{thm}\label{thm:poly}
With the preceding input there are fixed computable effectively
Northcott totally real multiquadratic fields $M^{\rm pol}
\subset L^{\rm pol}$ with everywhere split extension and a
family of intermediate fields $K_A^{\rm pol}$ indexed by
all $A\subseteq\N$. For every number field $E$ and finite
set of finite places $S$ there is a polynomial
$p_{E,S}\in\Z[n]$, independent of $A$, such that
\[
    P_{m,c(m)}(U,Y)=0,\qquad m=p_{E,S}(n),
\]
has finitely many points and trace exactly $A$, for all
$n\ge0$ and all rings
\[
    \OO_{K_A^{\rm pol}}\subseteq R
             \subseteq\OO_{E K_A^{\rm pol},S}.
\]
The same lattice, degree and marked local properties as in
Theorem~\ref{main:b} hold. Alternatively every computably
enumerable set has a realization by a computable field,
uniformly from its enumeration index. Each of these curves
has infinitely many integral points in $L^{\rm pol}$.
\end{thm}

\begin{proof}
Fix a program $j_0$ printing all natural numbers on every
input. At each entry designate all its steps on inputs $3n$
as distinguished test steps. At the first entry reserve
also all steps of this program on inputs $3n+1$ and $3n+2$
as $D_+$ and $D_-$. Leave the remaining steps spare. They
include infinitely many steps, for instance those of a
different program with the same outputs. The three classes
and the spares are computable from the step data. Construct
$M^{\rm pol}$ as in Lemma~\ref{lem:split}.

For $A\subseteq\N$ retain $D_+$ and the test steps with
input $3n$, $n\in A$, and output zero, in every entry.
Take $K_A^{\rm pol}$ to be the resulting $K(I)$ in the
notation of Section~\ref{marked}. Fix $E,S$ and set
\[
       p_{E,S}(n)=m_{E,S}(j_0,3n).
\]
At a retained step the representative $t_s,r_s$ gives the
full integral point after undoing the shift. At an omitted
test step the automorphism $\sigma_s$ may be extended to fix
$E$ by the tail independence above. It changes $z$ to $-z$
on the entire corresponding group and fixes
$E K_A^{\rm pol}$. No point of that group descends. At most
one group survives for each $n$ in this entry. The infinite
list of outputs in the top field gives infinitely many
distinct integral representatives.

Lattice preservation and the local assertions follow from
Propositions~\ref{prop:lattice} and~\ref{prop:marked}.
For recovery of $A$ it suffices to query the radical
at output zero in the first entry. For the computable
version retain instead the output equal to the first stage
at which $n$ appears in the given enumeration, if there is
such a stage. Membership of a particular step is determined
by running the enumeration through its specified output
number. This works in every entry with the same rule.
\end{proof}

The polynomial in this theorem has degree four in the two
unknowns. The degree in the input is not bounded by four.
Nor is there a single $p_{E,S}$ independent of the base
change. The purpose of changing the polynomial is precisely
to avoid the cutoff which was needed when the equations
themselves were kept fixed.

\subsection{Three different uniformities}

To summarize the logical dependence of the inputs, fix a set
whose trace is desired.
\begin{enumerate}
\item For a smooth plane closure we may prescribe a finite
localization at the outset. The cubic construction then
chooses equations and a top field adapted to it. The local
points in Proposition~\ref{prop:local} exist over every
rational completion without base change.
\item For the density-one construction, first prescribe the
rate $h$, then keep the top field, all the equations and
the infinite common set of denominators fixed. One can
subsequently adjoin any number field and invert finitely many
additional rational primes at the cost of a computable
initial segment. A different set $A$ changes only the chosen
subfield.
\item Under the polynomial construction input, the upper
field is again common. Adjoining a number field and choosing
a finite exceptional set changes an integer polynomial
of the index. Now every index is correct without discarding
any initial segment.
\end{enumerate}
These statements use three different extensions in general.
In particular the second and third constructions do not
yield a smooth projective plane model in the input
coordinates.

\section{Further consequences for finite solution sets}\label{further}

\subsection{Bounds for searches in a computable field}

For the smooth projective examples of Theorem~\ref{main:a}
take the ordinary halting set as $W$. For every rational $B_0\ge1$
there is an effective search on each equation for witnesses
with both coordinates of height at most $B_0$.
It is enough to list the bounded
elements of $K$ and impose the equation and integrality.
The following sharper obstruction concerns only an upper
bound for one witness on a positive instance.

\begin{cor}\label{cor:nobound}
For the computable field and sequence just specified there is
no total computable function $f:\N\to\N$ such that every
positive instance $i$ has an $R(K,S)$-point with both heights
at most $f(i)$. This holds even though positive instances have
full integral witnesses with both absolute degrees bounded
independently of $i$.
\end{cor}
\begin{proof}
The assumed bound and the terminating height enumeration
would decide the halting set. The membership test in the
largest ring is obtained by factoring denominators in a
finite field of definition. A negative instance has no
witness there, whereas a positive one would be found in
the bounded list. The degree assertion is part of
Theorem~\ref{main:a}.
\end{proof}

The same argument rules out a total computable bound on a
layer of the tower in which a witness first occurs when
the instance is positive. In this version one uses the
effective lists in Proposition~\ref{prop:list}. Individual
positive instances admit a search for their entire finite
list in the largest ring, conditional only on the instance
being positive: wait for service and use the list from that
finite step. No uniform stopping rule on negative instances
is supplied by finiteness.

\subsection{The minimum degree for simultaneous points}

Continue with the common cubic tower of Theorem~\ref{main:b}
in which every label is served. For a finite set $J$ of
output indices define $L_J$ to be the field obtained from
the common base by adjoining the distinguished radicals for
$J$, without any of the extra dummy indices. For this
subsection $M$ denotes the corresponding fixed base.

By independence in Lemma~\ref{lem:split},
$[L_J:M]=3^{|J|}$. The constructed points have $Y=w_{s(i)}$
and $T\in\Z[\sqrt2]\subset M$, so these particular witnesses
generate $L_J$ over $M$. A different point may depend on
earlier radicals as well. Its highest distinguished index
still imposes an independent degree cost, as follows.

\begin{thm}\label{thm:joint}
For every finite set $J$ of output labels the minimum degree
$[N:M]$ among finite intermediate fields $M\subseteq N
\subseteq L$ admitting points over $R(N,S)$ for all labels
in $J$ is exactly $3^{|J|}$. The same minimum is obtained
if all the points must lie in $\OO_N$.
\end{thm}
\begin{proof}
Choose any one point per label over $R(N,S)$ and order them
by increasing service number. In the compositum with $M$ of
their successive coordinate fields, the $j$-th point is
moved by $\sigma_{s}$ at its own service number $s$, by
\eqref{eq:sign}. The automorphism fixes $M$ and every
earlier point since their original layers precede $s$.
Consequently each new point raises the degree by at least
three: all finite subextensions over $M$ have degree a
power of three. The resulting field is contained in $N$.
The upper bound is supplied by the indicated integral
witnesses in $L_J$.
\end{proof}

In the quadratic tower the same argument gives minimum
degree $2^{|J|}$ over its common base for a finite list of
distinct output labels using the common denominators $\cP$.
Indeed any chosen point in $R(N,\cP)$ belongs to the group
of a service at some step, and these steps are distinct.
Here the group descriptions are in $E_i L$, so it is worth
checking that the automorphism for a later step fixes the
earlier point as an element of $L$. The point lies in
$L\cap E_iF_{s+1}$ if its service number is $s$. Independence
of the tail after that step over $E_iF_{s+1}$ gives
\[
       L\cap E_iF_{s+1}=F_{s+1}.
\]
For example every sign change of the tail extends fixing
$E_iF_{s+1}$, and the common fixed field of those signs
in $L$ is $F_{s+1}$. The later automorphism therefore fixes
the earlier point. Choosing one integral witness per label
gives the upper bound. Thus the exact degree calculation
persists even in the presence of infinitely many choices
of a service for each label.

\section*{Acknowledgements and disclosure}
The constructions of Taoyu Zhu cited below motivated the use
of separately protected extensions for low-degree curves.
OpenAI Codex developed the arguments and drafted the manuscript
with direction from the author. The mathematics and text are
primarily AI-generated. The arguments have not undergone
independent peer review or formal verification.

\end{document}